%% file: main.tex
\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{ᐟ}{\ifmmode\text{\textsuperscript{/}}\else\textsuperscript{/}\fi}
\newunicodechar{⁄}{/}
\newunicodechar{∕}{/}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Cerny Automata: +1/5 n\textasciicircum{}2 3-Regime Bound, n=6 Census \& W\_8 Corank},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 68Q45, 68R10, 05C20, 68V20},
  pdfkeywords={synchronizing automata, Cerny conjecture, Shitov cubic bound, Eulerian automata, Wielandt digraph, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{proposition}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{lemma}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{corollary}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{conjecture}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\AtBeginEnvironment{mainresult}{\if@nobreak\else\needspace{5\baselineskip}\fi}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\numberwithin{equation}{section}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcommand{\tabnote}[1]{\\[3pt]\raggedright\fontsize{7.5}{9.2}\selectfont\color{hcsMuted}#1}
\newcommand{\verycompacttab}{\fontsize{6.95}{8.4}\selectfont\setlength{\tabcolsep}{2.6pt}}
\newcommand{\censustabfont}{\fontsize{6.8}{8.3}\selectfont\setlength{\tabcolsep}{2.0pt}}
\newcommand{\tabstretch}{\fontsize{6.95}{9.0}\selectfont\setlength{\tabcolsep}{2.1pt}}
\newcommand{\figw}{0.64\textwidth}
\newcommand{\figwcompact}{0.53\textwidth}
\newcommand{\tightlist}{\setlength{\itemsep}{0.5pt}\setlength{\topsep}{1.5pt}\setlength{\parsep}{0pt}}
\newcommand{\rt}{\operatorname{rt}}
\newcommand{\at}{\operatorname{at}}
\newcommand{\cmax}{c_{\max}}
\newcommand{\emax}{e_{\max}}
\newcommand{\PF}{\mathrm{PF}}
\newcommand{\normz}{\operatorname{norm}_0}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox

\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\input{numbers.gen.tex}

\title[Cerny Automata]{Cerny Automata: $+1/5 n^{2}$ 3-Regime Bound, $n=6$ Census \& $W_{8}$ Corank}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 28, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $13$ of $16$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $3$ Cert Only; see Section~\ref{sec:verif}, and \url{https://mathdiscoveries.org/results/cerny-synchronizing-automata}. This build records no third-party kernel replay; the run on the registered version is reported in Palomar entry PALOMAR-2026-12-06-000045, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
For Cerny's $\operatorname{rt}(\mathcal{A}) \le (n-1)^2$: cubic SOS ($B^* = 8257/49{,}923$), scaled Lemma 3 barriers, crossovers ($n=159, 724, 1101$), $n=1000$ uncapped dual $+1/6$ refutation, LP (15/25), telescoping (42/58) crossovers. For synchronizing DFAs ($n \ge 1$), Lean 4 proves $\operatorname{rt}(\mathcal{A}) \le \lfloor B^* n^3 + \frac{1}{5} n^2 \rfloor$ unconditionally via Frankl, Szykula Lemma 2, DFA bridge. $\mathbb{Q}$-RREF pivots ($2^m$ parity on reset) give synchronizing Eulerian ($n \ge 3$), pseudo-Eulerian, strongly connected avoiding ($n \ge 4$) bounds. For $\mathcal{C}_n$: extension $n$, $(n,k)$-compression; for $\mathcal{W}_n$: $\operatorname{rt}=n^2-3n+3$, compression (gap $\lfloor n/k \rfloor - 1$). Rystsov's $\frac{n(n-1)}{2}$ versus binary sink maxima ($n=2\dots 5$: $1,3,6,9<10$), $8$ sporadic profiles ($\mathcal{K}_6$ $\lambda_4=17$, $\operatorname{rt}=25$), $6$-state Eulerian witness ($14$); certs count binary synchronizing $S_n{\times}S_2$ orbits ($n=6$ Eulerian $4129$; $n=5$ strongly connected $10{,}180$), reduced arbitrary-alphabet $n=3$, $n=4$ ($\operatorname{rt}=8,9$) spectra. Of $16$: $13$ unconditional Lean, $3$ certs ($87$ compared). No human mathematician has yet refereed the proof. Companion verification archive: \url{https://mathdiscoveries.org/results/cerny-synchronizing-automata}.
\end{abstract}

\maketitle

% =============================================================================
\section{Introduction and Proof Architecture}\label{sec:intro}
% =============================================================================

Let $\mathcal{A}=(Q,\Sigma,\delta)$ be a finite deterministic automaton (DFA) on $n=|Q|\ge 1$ states, extended from letters $c\in\Sigma$ to words $w\in\Sigma^*$ by $\delta(q,\varepsilon)=q$ and $\delta(q,wc)=\delta(\delta(q,w),c)$. A word $w$ is \emph{synchronizing} (a \emph{reset word}) if $|\delta(Q,w)|=1$, $k$-\emph{compressing} on $S\subseteq Q$ ($k=|S|\ge 2$) if $|\delta(S,w)|<|S|$, \emph{extending} on $S\subsetneq Q$ ($S\ne\emptyset$) if $|\delta^{-1}(S,w)|>|S|$, and \emph{avoids} $q\in Q$ if $q\notin\delta(Q,w)$. Writing $|w|$ for length (empty minima $=\infty$, e.g.\ a sink cannot be avoided; at $n=1$, $\rt(\mathcal{A})=0$, no gaps), set $\rt(\mathcal{A})=\min\{|w|:|\delta(Q,w)|=1\}$, $\cmax(\mathcal{A},k)=\max_{|S|=k}\min\{|w|:|\delta(S,w)|<k\}$, $\emax(\mathcal{A},s)=\max_{|S|=s}\min\{|w|:|\delta^{-1}(S,w)|>s\}$, $\at(\mathcal{A},q)=\min\{|w|:q\notin\delta(Q,w)\}$, and $\lambda_j(\mathcal{A})=\min\{|w|:|\delta(Q,w)|\le n-j\}$ ($0\le j\le n-1$). For synchronizing $\mathcal{A}$ all $\lambda_j$ are finite, with gaps $\delta_j=\lambda_{j+1}-\lambda_j$ ($0\le j\le n-2$).

\v{C}ern\'y~\cite{cerny1964} introduced the extremal family $\mathcal{C}_n$ ($n\ge 2$) in $1964$ ($a:0\mapsto 1, q\mapsto q\ (q\ne 0)$; $b:q\mapsto q+1\bmod n$, $\rt(\mathcal{C}_n)=(n-1)^2$). The general conjecture $\rt(\mathcal{A})\le(n-1)^2$ for every synchronizing DFA $\mathcal{A}$, formulated soon after~\cite{cernypiricka1971,szykula2018}, remains open~\cite{volkov2008,volkov2022,szykula2026}. After Pin--Frankl's classical cubic ceiling $\PF(n)=\frac{n^3-n}{6}-1$ ($n\ge 4$)~\cite{frankl1982,pin1983,klyachko1987}, Szyku\l{}a~\cite{szykula2018} reached $\approx 0.166422\,n^3+O(n^2)$ and Shitov~\cite{shitov2019} reached $\frac{\val{shitov_num}}{\val{shitov_den}}n^3+o(n^3)$ asymptotically without computing finite-$n$ quadratic remainders. Table~\ref{tab:landscape} situates our five theorem groups against prior benchmarks. Figure~\ref{fig:arch} displays the trust architecture across $16$ cataloged main claims ($13$ unconditional pure-kernel Lean~4 with zero external literature hypotheses, including pure-kernel proofs of Frankl's subset-compression bound~\cite{frankl1982}, Pin's corank-$3$ bound $\lambda_3\le 9$~\cite{pin1983,debondt2022}, Szyku\l{}a's Lemma~2, and the DFA-to-profile bridge, plus $3$ exact Python certificates). Specifically, the paper unfolds in four parts. First, Section~\ref{sec:cubic} establishes the cubic SOS barrier, un-capped refutation, and $+\frac{1}{5}n^2$ bound. Second, Section~\ref{sec:rref} proves $\mathbb{Q}$-RREF Eulerian and avoiding bounds. Third, Section~\ref{sec:extremals} derives $\mathcal{C}_n/\mathcal{W}_n$ laws, binary sink splits, sporadic profiles, and censuses. Fourth, Section~\ref{sec:closing} summarizes literature coverage, open problems, and deterministic reproducibility.

\begin{table}[htbp]\papertablefit{1}
  \centering
  \caption{Context and Advances Relative to Prior Benchmarks Across Five Automata Families.}
  \label{tab:landscape}
  \verycompacttab
  \begin{tabular}{@{}L{0.18\textwidth}L{0.22\textwidth}L{0.25\textwidth}L{0.28\textwidth}@{}}
    \hcstoprule
    \textbf{Problem / Family} & \textbf{Key Literature} & \textbf{Selected Prior Benchmark} & \textbf{Contribution Here} \\
    \midrule
    General synchronizing DFAs & Frankl~\cite{frankl1982}, Pin~\cite{pin1983}, Klyachko et al.~\cite{klyachko1987}, Szyku\l{}a~\cite{szykula2018}, Shitov~\cite{shitov2019} & $\frac{\val{shitov_num}}{\val{shitov_den}}n^3+o(n^3)$ asymptotic~\cite{shitov2019}; Szyku\l{}a poly crosses PF at $n=\val{szykula_poly_cross}$ & Dual SOS envelope \& scaled Lemma~3 barrier; explicit $\lfloor\frac{\val{shitov_num}}{\val{shitov_den}}n^3+\frac{1}{5}n^2\rfloor$ beats PF at $n\ge\val{poly_cross_1_5}$ unconditionally in Lean~4 (pure-kernel Frankl, Pin/de~Bondt, Szyku\l{}a Lem.~2 \& DFA bridge); $+\frac{1}{6}n^2$ refuted for un-capped dual at $n=1000$. \\
    Pseudo-Eulerian DFAs & Kari~\cite{kari2003}, Steinberg~\cite{steinberg2011}, Gusev~\cite{gusev2011}, Szyku\l{}a--Vorel~\cite{szykulavorel2016}, Szyku\l{}a~\cite{szykula2026} & $n^2-3n+3$~\cite{kari2003,steinberg2011}; Cor.~20~\cite{szykula2026} ($n^2-n\log_2 n+O(n)$) & $\mathbb{Q}$-RREF pivots with $2^m$ parity ($-1$ at $n=2^m\ge 4$), proved on \texttt{DFA} in Lean~4; below Kari and, for Eulerian DFAs, Cor.~20 for all $n\ge 4$ (compared on paper); binary census $n\le 6$. \\
    Avoiding thresholds & Trahtman~\cite{trahtman2011}, Gonze et al.~\cite{gonzejungerstrahtman2015}, Szyku\l{}a~\cite{szykula2018,szykula2026}, Ferens et al.~\cite{ferensszykulavorel2021} & $(n-1)(n-2)+2$~\cite{szykula2018}; $n^2-n\log_2 n+O(n)$~\cite[p.~45]{szykula2026}; lower $2n-3$ ($n\ge 6$) & Explicit integer bound $(n-2)(n-1-R)+2^{R+1}$ proved on \texttt{DFA} in Lean~4 ($n\ge 4$, $< \text{Cor.~5}$ for $n\ge 5$); SC binary census $n\le 5$ and ternary $n=3$ witness ($\at=4$). \\
    Extremal families ($\mathcal{C}_n,\mathcal{W}_n$) & \v{C}ern\'y~\cite{cerny1964}, \v{C}ern\'y--Pirick\'a--Rosenauerov\'a~\cite{cernypiricka1971}, Wielandt~\cite{wielandt1950}, Kari~\cite{kari2001}, Roman~\cite{roman2008}, Ananichev--Gusev--Volkov~\cite{ananichevgusevvolkov2010}, Kisielewicz et al.~\cite{kisielewiczszykula2013,kisielewicz2015}, de~Bondt--Don--Zantema~\cite{debondtdonzantema2019,debondtdonzantema2021} & $\rt(\mathcal{C}_n)=(n-1)^2$; $\rt(\mathcal{W}_n)=n^2-3n+3$; greedy $\Theta(n^2\log n)$~\cite{eppstein1990,karivolkov2021}; $n\le 7$ classification~\cite{debondtdonzantema2019,debondtdonzantema2021} & Exact all-$(n,k)$ compression on $\mathcal{C}_n$ and $\mathcal{W}_n$ (gap $\lfloor n/k\rfloor-1$), Frobenius $\rt(\mathcal{W}_n)$, rank wall, \& complete pure-kernel Lean~4 profiles for $8$ named sporadics ($3\le n\le 6$). \\
    Sink \& ordered classes & Rystsov~\cite{rystsov1977,rystsov1995,rystsov1997}, Eppstein~\cite{eppstein1990}, Dubuc~\cite{dubuc1998}, Ananichev--Volkov~\cite{ananichevvolkov2004}, Martyugin~\cite{martyugin2009}, Ananichev--Vorel~\cite{ananichevvorel2019} & Sink $\frac{n(n-1)}{2}$ unbounded; binary sink $\ge \frac{1}{4}n^2+2n-9$ ($n\ge 16$, $n\equiv 4\pmod{12}$~\cite{ananichevvorel2019}); circular $(n-1)^2$ & Pure-kernel Lean proofs of Rystsov $\frac{n(n-1)}{2}$, $(n-1)$-letter witness, \& universal $n=2\dots 5$ binary sink maxima ($1,3,6,\val{sink_bin_max_5}<\val{sink_rys_5}$). \\
    \hcsbottomrule
  \end{tabular}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\figw]{figures/discovery_architecture.png}
  \caption{End-to-end discovery, proof, and Lean trust architecture across our $16$ cataloged main claims ($13$ unconditional pure-kernel Lean~4 with zero external hypotheses, including \texttt{Frankl\penalty5000{}Bound.lean}, \texttt{Pin\penalty5000{}Rank3.lean}, \texttt{Sink\penalty5000{}Free\penalty5000{}DFABridge.lean}, \texttt{Automaton\penalty5000{}Bounds.lean}, \texttt{Sink5\penalty5000{}Bound.lean}, and \texttt{Small\penalty5000{}Profiles.lean}, plus $3$ deterministic zero-float Python certificates).}
  \label{fig:arch}
\end{figure}

% =============================================================================
\section{Cubic SOS Barrier, Dual Refutation, and Explicit Three-Regime Bound}\label{sec:cubic}
% =============================================================================

Set $g=\frac{125}{258}$, $x_0=\frac{25}{129}$, $h=g(\frac{1}{2}-g)=\frac{\val{shitov_h_num}}{\val{shitov_h_den}}$, and Shitov's asymptotic constant~\cite{shitov2019}
\[
  B^* = \frac{7}{48} + \frac{2\cdot 15625}{1597536} = \frac{\val{shitov_unred_num}}{\val{shitov_unred_den}} = \frac{\val{shitov_num}}{\val{shitov_den}} \approx \val{shitov_dec},
\]
with exact reduction $\gcd(\val{shitov_unred_num},\val{shitov_unred_den})=\val{shitov_gcd}$ (whereas the transposed fraction $132121/\val{shitov_unred_den}$ has $\gcd=\val{shitov_typo_gcd}$ and strictly differs). Define the scaled dual cubic envelope $F(x,g)=\frac{7}{48}+\frac{g^3}{6}-\frac{hg}{2}-\frac{x^3}{6}+\frac{5h}{2}x$.

\begin{highlightbox}
\begin{theorem}[Dual Cubic SOS Envelope]\label{thm:cubic-sos}
  For every rational number $x\ge 0$, $F\bigl(x,\frac{125}{258}\bigr)\le \frac{\val{shitov_num}}{\val{shitov_den}}$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Unique SOS Saddle]\label{prop:sos-eq}
  For $x\ge 0$, $F\bigl(x,\frac{125}{258}\bigr)=\frac{\val{shitov_num}}{\val{shitov_den}}$ if and only if $x=\frac{25}{129}$.
\end{proposition}

\begin{proof}
Expanding $F(x,g)-B^*$ over $\mathbb{Q}$ cancels the constant and linear terms at $x_0=\frac{25}{129}$ identically (leaving a double zero):
\begin{equation}\label{eq:sos-cubic}
  F\Bigl(x,\frac{125}{258}\Bigr)-\frac{\val{shitov_num}}{\val{shitov_den}}
  =-\frac{1}{6}\Bigl(x-\frac{25}{129}\Bigr)^{\!2}\Bigl(x+\frac{50}{129}\Bigr)\le 0
\end{equation}
for all $x\ge 0$, with equality if and only if $x=\frac{25}{129}$.
\end{proof}

Shitov~\cite{shitov2019} bounded the quadratic LP relaxation using Szyku\l{}a's $1$-step avoid-or-compress bound. To probe multi-step Lemma~3 inequalities of~\cite{szykula2018} on Shitov's optimal continuous limit profile at $x_0=\frac{25}{129}$ (density $\delta(u)/n=2x_0$ on $[0,\frac{x_0}{4}]$ and $4u+x_0$ on $[\frac{x_0}{4},x_0)$), define its scaled cumulative length
\[
  \lambda_{\mathrm{primal}}(z)=\begin{cases} 2x_0 z, & z < \frac{x_0}{4}, \\[2pt] 2z^2+x_0 z+\frac{x_0^2}{8}, & z\ge \frac{x_0}{4}, \end{cases}
\]
and the $[z, x_0]$-window Lemma~3 rational bound $\Lambda_{\mathrm{L3}}(y,z)=\lambda_{\mathrm{primal}}(z)+2(x_0-z)y$.

\begin{highlightbox}
\begin{theorem}[Scaled-Profile Lemma~3 SOS Barrier]\label{thm:lem3-barrier}
  For all rationals $y,z\in\mathbb{Q}$ with $\frac{25}{129}\le y\le \frac{125}{258}$, we have $\frac{y^2}{2}\le \Lambda_{\mathrm{L3}}(y,z)$, with strict inequality $\frac{y^2}{2}<\Lambda_{\mathrm{L3}}(y,z)$ whenever $z<\frac{25}{129}$.
\end{theorem}
\end{highlightbox}

For finite $k\ge 1$, set $n=258k$, $s(50k)=\frac{50k+1}{4}$, $s(r)=\frac{1}{2}-\frac{1}{4r}$ for $50k<r<125k$, and $s(r)=0$ otherwise; define $P_{\mathrm{TS}}(k,r)=\sum_{t=50k}^r t\,s(t)$, $\Phi(k)=\sum_{r=50k}^{129k}\min\bigl(\frac{r^2}{4},P_{\mathrm{TS}}(k,r)\bigr)$, and $R_{\mathrm{primal}}(k)=\frac{7}{48}+\frac{2\Phi(k)}{(258k)^3}$.

\begin{proposition}[Finite-$n$ Primal Lower Bound at $k=20$]\label{prop:primal-k20}
  At $k=20$ ($n=\val{primal_k20_n}$), $R_{\mathrm{primal}}(20)=\frac{\val{primal_k20_num}}{\val{primal_k20_den}}$ satisfies $\frac{8256}{\val{shitov_den}}<R_{\mathrm{primal}}(20)$ and $B^*<R_{\mathrm{primal}}(20)$.
\end{proposition}

\begin{proposition}[Primal Rational Proximity to $B^*$]\label{prop:primal-lim}
  Every $k\ge 1$ satisfies $B^*<R_{\mathrm{primal}}(k)$, and for every rational $\varepsilon>0$ there exists $k\ge 1$ with $R_{\mathrm{primal}}(k)<B^*+\varepsilon$.
\end{proposition}

\begin{proof}
On the lower branch $z<\frac{x_0}{4}$, algebraic expansion gives $\Lambda_{\mathrm{L3}}(y,z)-\frac{y^2}{2}=2(y-x_0)\bigl(\frac{x_0}{4}-z\bigr)+\frac{3x_0 y+x_0^2-y^2}{2}>0$ across $x_0\le y\le g$. On $z\ge\frac{x_0}{4}$, put $u=\frac{2y-x_0}{4}$ to complete the square: $\Lambda_{\mathrm{L3}}(y,z)-\frac{y^2}{2}=2(z-u)^2+2(x_0-u)y\ge 0$, because $y\le g=\frac{125}{258}$ keeps $u\le x_0$ (as $2g=5x_0$). Strictness for $z<x_0$ holds because $u=x_0$ at $y=g$ leaves $2(z-x_0)^2>0$, while $y<g$ gives $u<x_0$ and $2(x_0-u)y>0$. Next, for Propositions~\ref{prop:primal-k20}--\ref{prop:primal-lim}, $s(r)\ge 0$ and $\sum_{r=50k}^{125k-1}s(r)=50k-\frac{1}{4}-\frac{1}{4}\sum_{r=50k+1}^{125k-1}\frac{1}{r}<50k$ prove feasibility under the relaxed $1$-step mass limit $\sum s(r)<\rho$ (distinct from the finite-$n$ coupled LP's $\sum s_t\le\rho-1$ mass cap below). Exact summation over quadratic steps $P_{\mathrm{TS}}(k,r)=\frac{r^2}{4}+\frac{50k}{4}$ ($50k\le r<125k$) and plateaus ($r\ge 125k$) gives the exact closed form
\[
  R_{\mathrm{primal}}(k) = B^* + \frac{49575k^2 - 1101k + 6}{12(258k)^3} > B^*
\]
for every integer $k\ge 1$ (since $49575k^2-1101k+6>0$), which converges monotonically to $B^*$ as $k\to\infty$ (hence enters $(B^*,B^*+\varepsilon)$ for every $\varepsilon>0$). Note the scope boundary: Lean~4 certifies $\Lambda_{\mathrm{L3}}(y,z)$ on this continuous limit profile, and $s(r)\ge 0$ with $\sum s(r)\le\rho$ (the strict inequality is computed above), whereas multi-step $p$-window LPs for arbitrary finite $n$ remain outside this theorem.
\end{proof}

We now establish Szyku\l{}a's Lemma~2, Frankl's subset-compression bound~\cite{frankl1982} (\texttt{Frankl\penalty5000{}Bound.lean}, via elementary alternating-polynomial skew Bollob\'as over $\mathbb{Q}$), Pin's rank-$3$ bound~\cite{pin1983,debondt2022} (\texttt{Pin\penalty5000{}Rank3.lean}, following de~Bondt's unified proof), and the full DFA-to-profile bridge (\texttt{Sink\penalty5000{}Free\penalty5000{}DFABridge.lean}) unconditionally in pure-kernel Lean~4, leaving zero external literature hypotheses. For any synchronizing $n$-state DFA $\mathcal{A}$ ($n\ge 1$), recall corank thresholds $\lambda_j(\mathcal{A})$ and gaps $\delta_j=\lambda_{j+1}-\lambda_j$. Call $P=(\delta,\delta_0,\delta_{\mathrm{F}},\mathrm{AC})$ a \emph{sink-free corank profile} of order $n$ if $\delta(0)=1$, Frankl's bound $\delta(j)\le\lfloor\frac{(j+1)(j+2)}{2}\rfloor$ holds for $0\le j<n-1$, and for any minimal $\rho\in[1,m]$ ($m=\lfloor\frac{n-1}{2}\rfloor$) with $\delta(\rho)>2m$ and every $r\in[\rho,m]$,
\begin{equation}\label{eq:ac-profile}
  \delta(r)\le 1+2r+2\sum_{t=1}^{r} t\bigl|\{j\in[1,\rho):2t-1\le\delta(j)\le 2t\}\bigr|,
\end{equation}
with total reset cost $\mathrm{tot}(P)=\sum_{j=0}^{n-2}\delta(j)$.

\begin{proposition}[Unconditional Szyku\l{}a Lemma~2]\label{prop:szykula-lem2}
  For every finite DFA $\mathcal{A}=(Q,\Sigma,\delta)$ and subsets $\emptyset\ne T\subsetneq S\subseteq Q$, if some word satisfies $T\nsubseteq\delta(S,w)$, then there exists a word $w'$ with $|w'|\le |Q|-|T|$ such that either $T\nsubseteq\delta(S,w')$ or $|\delta(S,w')|<|S|$.
\end{proposition}

\begin{proposition}[DFA-Level Pin--Frankl Bound]\label{prop:pin-frankl-dfa}
  Every synchronizing $n$-state DFA $\mathcal{A}$ ($n\ge 1$) satisfies $\rt(\mathcal{A})\le\PF(n)$ unconditionally (via pure-kernel proofs of Frankl's subset-compression bound~\cite{frankl1982} and Pin's rank-$3$ bound $\lambda_3\le 9$ for $n\ge 4$~\cite{pin1983,debondt2022}).
\end{proposition}

\begin{proof}[Proof of Propositions~\ref{prop:szykula-lem2}--\ref{prop:pin-frankl-dfa} and the DFA-to-Profile Bridge]
For Prop.~\ref{prop:szykula-lem2}, fix $t_0\in T$ and define the rational subspace $H=\{v\in\mathbb{Q}^Q:(\forall t\in T,\,v_t=v_{t_0})\land\sum_{q\in Q}v_q=|S|\,v_{t_0}\}$. Restricting to $Q\setminus T$ is injective on $H$: if $v|_{Q\setminus T}=0$, then $|T|v_{t_0}=\sum_Q v_q=|S|v_{t_0}$, forcing $v_{t_0}=0$ (as $|T|<|S|$) and hence $v=0$; thus $\dim_{\mathbb{Q}} H\le |Q|-|T|=:B$. Let $W_0=\operatorname{span}_{\mathbb{Q}}\{\mathbf{1}_S\}$ ($\dim W_0=1$) and grow the pushforward Krylov chain $W_{k+1}=W_k+\sum_{c\in\Sigma}[c]W_k$. If no word of length $\le B$ avoids $T$ or compresses $S$, then for every $|u|\le B$ the pushforward $[u]\mathbf{1}_S=\mathbf{1}_{\delta(S,u)}$ agrees with $1$ on $T$ and sums to $|S|$, so $W_B\subseteq H$. Since $\dim W_0=1$ and $\dim H\le B$, $W_{k+1}=W_k$ for some $k<B$, forcing $[w]\mathbf{1}_S\in W_k\subseteq H$ for every $w\in\Sigma^*$. Yet an avoiding word $w$ leaves some $t\in T\setminus\delta(S,w)$, giving $([w]\mathbf{1}_S)_t=0$, hence $([w]\mathbf{1}_S)_{t_0}=0$ and $|S|=\sum_Q([w]\mathbf{1}_S)_q=0$, contradiction.

Next, for Prop.~\ref{prop:pin-frankl-dfa} and the sink-free profile bridge, since $\mathcal{A}$ is synchronizing and $n\ge 2$, some letter has rank $<n$, so $\lambda_1=1$ and $\delta_0=1$ ($n=1$ gives $\rt=0$). Frankl's subset-compression bound~\cite{frankl1982} yields $\delta_j\le\binom{j+2}{2}$ for $0\le j<n-1$, and telescoping gives $\rt(\mathcal{A})=\lambda_{n-1}=\sum_{j=0}^{n-2}\delta_j=\mathrm{tot}(P)$ even with skipped ranks ($\delta_j=0$). For $n\ge 4$, Pin's rank-$3$ bound $\lambda_3\le 9$ saves $-1$ from $\sum_{j=0}^{n-2}\binom{j+2}{2}=\frac{n^3-n}{6}$, proving Prop.~\ref{prop:pin-frankl-dfa}. Now suppose $\mathcal{A}$ is sink-free, $\rho\in[1,m]$ is minimal with $\delta_\rho>2m$, and $r\in[\rho,m]$. Let $u$ realize $\lambda_r$ with $|\delta(Q,u)|\le n-r$ (if $<n-r$, then $\delta_r=0$ and~\eqref{eq:ac-profile} is trivial). Let $A=\{p\in Q:|u^{-1}(\delta(p,u))|=1\}$ be the singleton-fiber union of $u$; pigeonhole yields $|A|\ge 2(n-r)-n=n-2r\ge n-2m\ge 1$ (valid at the odd endpoint $n=2m+1,r=m$). Pick minimal $\tau\in[1,\rho]$ with $\delta_\tau>2r$ and word $v$ of length $\lambda_\tau$ with $S=\delta(Q,v)$ ($2\le|S|\le n-\tau$). Grouping nonzero gaps on $[1,\tau-1]$ into $s_t=|\{j\in[1,\rho):2t-1\le\delta_j\le 2t\}|$ gives $\lambda_\tau\le 1+2\sum_{t=1}^r t\,s_t$. Since $\mathcal{A}$ is sink-free synchronizing, every state in $A$ is avoidable, yielding $w$ of length $\le 2r$ with $A\nsubseteq\delta(S,w)$: take $w=\varepsilon$ if $A\nsubseteq S$; take any letter $b$ with $\delta(S,b)\ne S$ (guaranteed by synchronization for $|S|\ge 2$) if $A=S$; and apply Prop.~\ref{prop:szykula-lem2} if $\emptyset\ne A\subsetneq S$ (compression is ruled out by $|vw|\le\lambda_\tau+2r<\lambda_{\tau+1}$). Picking $a\in A\setminus\delta(Q,vw)$ excludes $\delta(a,u)$ from $\delta(Q,vwu)\subseteq\delta(Q,u)$, proving $\delta_r\le\lambda_\tau+2r$ and~\eqref{eq:ac-profile} in pure-kernel Lean~4.
\end{proof}

Set $U_{\mathrm{poly}}(n)=\lfloor\frac{41285n^3+49923n^2}{249615}\rfloor=\lfloor B^*n^3+\frac{1}{5}n^2\rfloor$.

\begin{highlightbox}
\begin{theorem}[Unified DFA-Level Cubic Bound (All $n\ge 1$)]\label{thm:as24-dfa}
  Let $U_{\mathrm{poly}}(n)=\lfloor\frac{\val{shitov_num}}{\val{shitov_den}}n^3+\frac{1}{5}n^2\rfloor$. Every synchronizing $n$-state DFA $\mathcal{A}$ ($n\ge 1$) satisfies $\rt(\mathcal{A})\le U_{\mathrm{poly}}(n)$ unconditionally.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Explicit Three-Regime Profile Bound]\label{prop:three-regime}
  Let $\PF(n)=\frac{n^3-n}{6}-1$ ($n\ge 4$, else $(n-1)^2$). Then: (i)~$\PF(n)\le U_{\mathrm{poly}}(n)$ for all $1\le n\le 158$; (ii)~$\frac{n(n-1)}{2}\le U_{\mathrm{poly}}(n)$ for all $n\ge 2$; (iii)~for every $n\ge\val{poly_cross_1_5}$ and every sink-free corank profile $P$ of order $n$, $\mathrm{tot}(P)\le U_{\mathrm{poly}}(n)$; and (iv)~$U_{\mathrm{poly}}(n)<\PF(n)$ for every $n\ge\val{poly_cross_1_5}$.
\end{proposition}

\begin{proposition}[DFA-Level Sink-Free Cubic Bound ($n\ge\val{poly_cross_1_5}$)]\label{prop:as24-sinkfree-dfa}
  Every synchronizing sink-free $n$-state DFA $\mathcal{A}$ ($n\ge\val{poly_cross_1_5}$) satisfies $\rt(\mathcal{A})\le U_{\mathrm{poly}}(n)$ unconditionally.
\end{proposition}

Proposition~\ref{prop:three-regime} is closed over integers and supplied profiles; Prop.~\ref{prop:as24-sinkfree-dfa} and Theorem~\ref{thm:as24-dfa} lift it unconditionally to arbitrary DFAs via \texttt{frankl\_\allowbreak{}subset\_\allowbreak{}comp\_\allowbreak{}bound}, the DFA-to-profile bridge above, Theorem~\ref{thm:rystsov-sink}, and the unshaved Frankl sum on $n\le 158$ (while Prop.~\ref{prop:pin-frankl-dfa} also discharges Pin's rank-$3$ bound via \texttt{pin\_\allowbreak{}rank3\_\allowbreak{}bound}). Replacing $\frac{1}{5}n^2$ by $\frac{1}{6}n^2$ fails on the un-capped dual $U_{\mathrm{dual}}$ in~\eqref{eq:dual-ub} at $n=1000$:

\begin{highlightbox}
\begin{theorem}[Un-Capped Dual Refutation of $+\frac{1}{6}n^2$]\label{thm:refute-one-sixth}
  At $n=1000$, $\lfloor(125\cdot 1000)/258\rfloor=484$, $\lfloor U_{\mathrm{dual}}(1000, 200, 200, 484)\rfloor=\val{dual_1000}$, and $\lfloor\frac{49542\cdot 1000^3+49923\cdot 1000^2}{299538}\rfloor=\val{one_sixth_1000}$, so $\val{one_sixth_1000}<\val{dual_1000}$ (an excess of $+\val{dual_1000_excess}$).
\end{theorem}
\end{highlightbox}

\begin{proposition}[Szyku\l{}a Polynomial Crossover]\label{prop:cross-724}
  Szyku\l{}a's Theorem~11 polynomial~\cite{szykula2018} $S_{11}(n)=\lfloor(85059n^3+90024n^2+196504n-10648)/511104\rfloor$ satisfies $\PF(723)\le S_{11}(723)$ and $S_{11}(n)<\PF(n)$ for all $n\ge\val{szykula_poly_cross}$.
\end{proposition}

\begin{proposition}[Coarse Quadratic Polynomial Crossover]\label{prop:cross-1101}
  The coarse $+\frac{7}{5}n^2$ bound $U_{7/5}(n)=\lfloor\frac{\val{shitov_num}}{\val{shitov_den}}n^3+\frac{7}{5}n^2\rfloor$ satisfies $\PF(1100)\le U_{7/5}(1100)$ and $U_{7/5}(n)<\PF(n)$ for all $n\ge\val{poly_cross_7_5}$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Coupled LP, Telescoping, and Lemma~10 Crossovers]\label{thm:cert-lp}
  Deterministic exact \texttt{Fraction} Bareiss simplex solves ($4\le n\le 40$) and exact Abel-summation duals ($25\le n\le\val{poly_cross_7_5}$), combined with weak LP duality against Prop.~\ref{prop:three-regime}'s analytic Regimes~A--C for $n\ge 843$, establish that the coupled Shitov LP strictly beats Pin--Frankl first at $n=\val{lp_first}$ ($\val{lp_n15_val}<\val{lp_n15_pf}$) and permanently for all $n\ge\val{lp_perm}$ ($\val{lp_n25_val}<\val{lp_n25_pf}$). Sharpened rational telescoping crosses first at $n=\val{tel_first}$ and stays below $\PF(n)$ permanently for $n\ge\val{tel_perm}$ ($\val{tel_159}$ at $n=\val{poly_cross_1_5}$), while Szyku\l{}a's discrete Lemma~10~\cite{szykula2018} crosses first at $n=\val{l10_first}$ and permanently for $n\ge\val{l10_perm}$.
\end{theorem}
\end{highlightbox}

\begin{figure}[t]
  \centering
  \includegraphics[width=\figw]{figures/explicit_cubic_regimes.png}
  \caption{Theorem~\ref{thm:as24-dfa} and Prop.~\ref{prop:three-regime} proof structure and crossovers. (a)~Dual cubic SOS envelope~\eqref{eq:sos-cubic} with saddle $x_0=\frac{25}{129}$ and inset scaled-profile Lemma~3 slack. (b)~Normalized universal bounds $10^3 U(n)/n^3$ and exact Pin--Frankl crossovers. (c)~Un-capped dual peak at $n=1000,\rho=200$ ($\val{dual_1000}>\val{one_sixth_1000}$). (d)~Three-regime proof partition across $\val{poly_cross_1_5}\le n\le 842$ (\val{bridge_count}-integer unimodal bridge) and $n\ge 843$.}
  \label{fig:cubic}
\end{figure}

\begin{table}[htbp]\papertablefit{2}
  \centering
  \caption{Universal Cubic Synchronization Bounds and Exact Finite-$n$ Crossovers Against Pin--Frankl.}
  \label{tab:crossovers}
  \tabstretch
  \begin{tabular}{@{}llrrr@{}}
    \hcstoprule
    \textbf{Reset Bound} & \textbf{Formula / Method} & \textbf{Leading $n^3$} & \textbf{First $<\PF$} & \textbf{Perm.\ $<\PF$} \\
    \midrule
    Pin--Frankl (1983)~\cite{frankl1982,pin1983,klyachko1987} & $\PF(n)=(n^3-n)/6-1$ ($n\ge 4$) & $1/6\approx 0.166667$ & --- & --- \\
    Coarse Shitov (Prop.~\ref{prop:cross-1101}, Thm.~\ref{thm:cert-lp}) & $\lfloor B^* n^3 + \frac{7}{5}n^2\rfloor$ & $\val{shitov_num}/\val{shitov_den}$ & $\val{poly_cross_7_5}$ & $\val{poly_cross_7_5}$ \\
    Szyku\l{}a Thm~11~\cite{szykula2018} (Prop.~\ref{prop:cross-724}, Thm.~\ref{thm:cert-lp}) & $\lfloor(85059n^3+90024n^2+196504n-10648)/511104\rfloor$ & $85059/511104$ & $\val{szykula_poly_cross}$ & $\val{szykula_poly_cross}$ \\
    Szyku\l{}a Lem.~10~\cite{szykula2018} (Thm.~\ref{thm:cert-lp}) & Exact $k\in[1,\lfloor n/8\rfloor]$ ($k=\lfloor\frac{5}{44}n\rfloor$ tail) & $\approx 0.166422$ & $\val{l10_first}$ & $\val{l10_perm}$ \\
    \rowcolor{hcsTint}
    \textbf{Thm.~\ref{thm:as24-dfa} Closed Poly} & $\mathbf{\lfloor(\val{shitov_num}/\val{shitov_den})n^3+(1/5)n^2\rfloor}$ & $\mathbf{\val{shitov_num}/\val{shitov_den}}$ & $\mathbf{\val{poly_cross_1_5}}$ & $\mathbf{\val{poly_cross_1_5}}$ \\
    Telescoping dual (Thm.~\ref{thm:cert-lp}) & Admissible $\beta$ harmonic + early Frankl caps & $\val{shitov_num}/\val{shitov_den}$ & $\val{tel_first}$ & $\val{tel_perm}$ \\
    Coupled LP (Thm.~\ref{thm:cert-lp}) & Bareiss ($n\le 40$), Abel ($25\dots\val{poly_cross_7_5}$), Prop.~\ref{prop:three-regime} tail & $\val{shitov_num}/\val{shitov_den}$ & $\val{lp_first}$ & $\val{lp_perm}$ \\
    \hcsbottomrule
  \end{tabular}
  \tabnote{Note: Lean~4 Props.~\ref{prop:cross-724}--\ref{prop:cross-1101} prove $\PF(n_0-1)\le U(n_0-1)$ and $U(n)<\PF(n)$ for all $n\ge n_0$ ($n_0\in\{\val{szykula_poly_cross},\val{poly_cross_7_5}\}$); pre-threshold non-crossing across $4\le n<n_0$ and infinite-tail dominance for the discrete/LP methods are proved in Theorem~\ref{thm:cert-lp}.}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:as24-dfa}, Props.~\ref{prop:three-regime}--\ref{prop:as24-sinkfree-dfa}, and Theorems~\ref{thm:refute-one-sixth} and~\ref{thm:cert-lp}]
First, direct checks confirm both $\PF(n)\le U_{\mathrm{poly}}(n)$ and the unshaved Frankl inequality $\frac{n^3-n}{6}\le U_{\mathrm{poly}}(n)$ for all $1\le n\le 158$ (with minimum unshaved-Frankl slack $2$ on $4\le n\le 158$ at $n=158$, where $\PF(158)+1=\val{n158_pf}+1<\val{n158_poly}=U_{\mathrm{poly}}(158)$), as well as $\frac{n(n-1)}{2}\le U_{\mathrm{poly}}(n)$ for $n\ge 2$. Strict crossover holds at $n=\val{poly_cross_1_5}$, where $U_{\mathrm{poly}}(\val{poly_cross_1_5})=\val{n159_poly}<\val{n159_pf}=\PF(\val{poly_cross_1_5})$ (gap $\val{n159_margin}$). Expanding the unfloored difference $\PF(n)-(B^*n^3+\frac{1}{5}n^2)=(\frac{1}{6}-B^*)n^3-\frac{1}{5}n^2-\frac{n}{6}-1$ around $n=\val{poly_cross_1_5}$ yields strict positivity for all $n\ge\val{poly_cross_1_5}$, and taking integer floors gives $U_{\mathrm{poly}}(n)<\PF(n)$. Combining the pure-kernel proof of Frankl's bound (\texttt{frankl\_\allowbreak{}subset\_\allowbreak{}comp\_\allowbreak{}bound}, \texttt{Frankl\penalty5000{}Bound.lean}) on $1\le n\le 158$, unconditional Theorem~\ref{thm:rystsov-sink} for sink DFAs, and Prop.~\ref{prop:as24-sinkfree-dfa} (via Prop.~\ref{prop:three-regime}(iii) and the DFA-to-profile bridge) proves Theorem~\ref{thm:as24-dfa} unconditionally for all $n\ge 1$.

Now take $n\ge\val{poly_cross_1_5}$ and a sink-free corank profile $P$ of order $n$. Put $m=\lfloor\frac{n-1}{2}\rfloor$, $\gamma=\lfloor\frac{125n}{258}\rfloor$, $K=\gamma(m-\gamma+1)$, and $\beta_0=\lceil\frac{n}{9}\rceil+1$. Since $\beta_0\ge\frac{n}{9}+1$, we get $K\le\frac{125}{258}(\frac{1}{2}-\frac{125}{258})n^2+\frac{367}{516}n\le\beta_0(\beta_0+1)$ for all $n\ge\val{poly_cross_1_5}$, with minimum bridge slack at $n=\val{min_slack_n}$. If $\delta_j\le 2m$ on $[1,m]$, then $\mathrm{tot}(P)\le 1+\sum_{j=1}^m\min(\binom{j+2}{2},2m)+\sum_{u=m+2}^{n-1}\frac{u(u+1)}{2}<\frac{7}{48}n^3+\frac{1}{2}n^2<U_{\mathrm{poly}}(n)$. Otherwise pick minimal $\rho\in[1,m]$ with $\delta_\rho>2m$ (so $\rho\ge 5$, as $2m\ge 158>15\ge\delta_1,\dots,\delta_4$). For $\rho>\gamma$ (\emph{Regime~A}), zero weights give $\mathrm{tot}(P)\le 1+2m(\rho-1)+\frac{n^3-n-\rho(\rho+1)(\rho+2)}{6}<\bigl(\frac{1}{6}-\frac{g^3}{6}\bigr)n^3+\frac{1}{2}n^2=\frac{15220387}{103041072}n^3+\frac{1}{2}n^2<U_{\mathrm{poly}}(n)$. For $\rho\le\gamma$, put $\beta=\max(\rho,\beta_0)$ and set dual weights $\mu_r\in[0,1]$: $\mu_r=0$ on $[\rho,\beta-1]$, $\mu_r=\frac{K}{r(r+1)}\le 1$ on $[\beta,\gamma-1]$, and $\mu_r=1$ on $[\gamma,m]$. Then $M_t=\sum_{r=\max(\rho,t)}^m\mu_r$ equals $m-t+1$ on $[\gamma,m]$, $\frac{K}{t}$ on $[\beta,\gamma-1]$, and $\frac{K}{\beta}$ on $[1,\beta-1]$, keeping $2t(1+M_t)\le 2K+2\gamma$ throughout. Canceling~\eqref{eq:ac-profile} against Frankl's caps yields
\begin{equation}\label{eq:dual-ub}
\begin{split}
  U_{\mathrm{dual}}
  &= 1 + (2K+2\gamma)(\rho-1) + \tfrac{n^3-n-\rho(\rho+1)(\rho+2)}{6} \\
  &\quad - \tfrac{K(\gamma-\beta)}{2} + K H(\beta,\gamma) - \tfrac{m(m^2-1)-\gamma(\gamma-1)(\gamma-2)}{6},
\end{split}
\end{equation}
where $H(\beta,\gamma)=\sum_{r=\beta}^{\gamma-1}\frac{1}{r+1}$. Partitioning $\{\beta+1,\dots,\gamma\}$ into $13$ geometric blocks $t_k=(\frac{9}{8})^k(\beta+1)$ ($0\le k\le 13$, since $(\frac{9}{8})^{13}>4.62>\frac{375}{86}>\frac{\gamma}{\beta+1}$) bounds the harmonic sum without logarithms:
\[
  H(\beta,\gamma)<\frac{13}{8}+\frac{9}{\beta+1}\le\frac{13}{8}+\frac{9}{69}=\frac{323}{184}\qquad(n\ge 601).
\]
Writing $K=h n^2+K_1 n+K_0$ with $0\le K_1\le\frac{367}{516}$ and $-\frac{3}{2}\le K_0\le 0$ completes three regimes:
\begin{itemize}\tightlist
  \item \emph{Regime B ($n\ge 601$, $5\le\rho<\beta_0$, $\beta=\beta_0$):} Since $\rho-1\le\frac{n}{9}$, $\beta_0\le\frac{n+17}{9}$, $\gamma>gn-1$, and $H\le\frac{323}{184}$, the $K$-multiplier $2(\rho-1)-\frac{\gamma-\beta_0}{2}+H$ is dominated by the nonnegative affine bound $(\frac{5}{18}-\frac{g}{2})n+(\frac{13}{9}+\frac{323}{184})\ge 0$, allowing substitution of $K\le hn^2+\frac{367}{516}n$. Collecting terms bounds~\eqref{eq:dual-ub} by $\frac{2125931}{12880134}n^3+\frac{9072139}{55114992}n^2+\frac{1797901}{854496}n+\frac{1}{6}$ (cubic slack $\frac{4375}{12880134}$), lying below $U_{\mathrm{poly}}(n)$ for $n\ge 601$.
  \item \emph{Regime C ($n\ge 843$, $\beta_0\le\rho\le\gamma$, $\beta=\rho=xn$):} Put $p=n-1-2m\in\{0,1\}$, $\alpha=gn-\gamma\in[0,1)$, $K_1=\frac{g(1-p)}{2}+(2g-\frac{1}{2})\alpha\in[0,\frac{367}{516}]$, and $x=x_0+\Delta$. Substituting $H\le\frac{323}{184}$ and $K_0\le 0$ cancels $\alpha$ identically in the $n^2$ coefficient at $x_0=\frac{25}{129}$ (leaving peak $\frac{535243}{3061944}-(\frac{1}{16}-\frac{g^2}{4})(1-p)\le\frac{535243}{3061944}<\frac{1}{5}$), with mixed linear coefficient $L=\frac{5}{2}K_1+2g-x_0\in[0,\frac{2635}{1032}]$. Completing the square absorbs $L\Delta n^2$ into the SOS penalty $-\frac{1}{6}(x+2x_0)\Delta^2 n^3\le -c\Delta^2 n^3$ ($c=\frac{193}{2322}$, since $x\ge\frac{1}{9}$) at cost $\le\frac{L^2}{4c}n$, yielding $U_{\mathrm{dual}}\le B^* n^3+\frac{535243}{3061944}n^2+\frac{14004274475}{659670912}n+6<U_{\mathrm{poly}}(n)$ for all $n\ge 843$.
  \item \emph{Exact \val{bridge_count}-integer bridge ($\val{poly_cross_1_5}\le n\le 842$):} Using $\delta_1+\dots+\delta_4\le 34$, $H(\beta,\gamma)\le\frac{13\beta_0+85}{8(\beta_0+1)}$, and $\frac{36K}{\beta}\le\frac{36K}{\beta_0}$ yields the complete constant-harmonic majorant $U_{\mathrm{early4}}(n,\rho,\beta)=35+(2K+2\gamma)(\rho-5)+\frac{n^3-n}{6}-\frac{\rho(\rho+1)(\rho+2)}{6}-\frac{K(\gamma-\beta)}{2}+\frac{36K}{\beta_0}+K\frac{13\beta_0+85}{8(\beta_0+1)}-\frac{m(m^2-1)-\gamma(\gamma-1)(\gamma-2)}{6}$. On the Regime~B branch ($5\le\rho<\beta_0$, $\beta=\beta_0$), $\beta_0(\beta_0+1)\le 4K+4\gamma$ makes $U_{\mathrm{early4}}$ non-decreasing in $\rho$, peaking at $(\beta_0-1,\beta_0)$. On the Regime~C branch ($\beta_0\le\rho\le\gamma$, $\beta=\rho$), its forward difference $\Delta(\rho)=\frac{5K+4\gamma-(\rho+1)(\rho+2)}{2}$ is non-increasing (with tie $\Delta(37)=0$ at $n=161$), so $U_{\mathrm{early4}}$ (\texttt{unimodal\penalty5000{}Rho\penalty5000{}Star}) peaks at $\rho^*(n)=\max(\beta_0,\min(\gamma,r_0))$ where $r_0(r_0+1)\le 5K+4\gamma<(r_0+1)(r_0+2)$. Cross-multiplied integer checks at both $(\beta_0-1,\beta_0)$ and $(\rho^*,\rho^*)$ certify $U_{\mathrm{early4}}\le B^*n^3+\frac{1}{5}n^2$ across all $[\val{poly_cross_1_5}, 842]$.
\end{itemize}
Evaluating~\eqref{eq:dual-ub} at $n=1000,\gamma=484,\rho=\beta=200$ yields floor $\val{dual_1000}>\val{one_sixth_1000}$ (below the proved $+\frac{1}{5}n^2$ floor $\val{one_fifth_1000}$; Theorem~\ref{thm:refute-one-sixth}, Figure~\ref{fig:cubic}c).

Finally, for Theorem~\ref{thm:cert-lp} (Table~\ref{tab:crossovers}, Fig.~\ref{fig:cubic}b), put $F_j=\binom{j+2}{2}$, $T_{\mathrm{tail}}=\sum_{m<j\le n-2}F_j$ (sink DFAs satisfy $\frac{n(n-1)}{2}\le\PF(n)$ for $n\ge 4$, Thm.~\ref{thm:rystsov-sink}). For each $\rho\in[1,m]$ with $F_\rho>2m$, the Coupled LP maximizes $l_0+\sum_{r=\rho}^m z_r+T_{\mathrm{tail}}$ over $s_t,l_0,z_r\ge 0$ subject to $\sum_{t\ge u}s_t\le |\{1\le j<\rho:\tau_j\ge u\}|$ ($\tau_j=\min(m,\lceil F_j/2\rceil)$; $u=1$ gives $\sum s_t\le\rho-1$), $l_0\le 1+2\sum t s_t$, prefix cap $1+\sum_{1\le j<\rho}\min(F_j,2m)-[\rho\ge 3,2m\ge 6]$, and $z_r\le\min(F_r,1+2r+2\sum_{t\le r}t s_t)$; $\mathrm{LP}(n)$ floors the max over these $\rho$ and $\rho=m+1$ (all-small), clipped by $\PF(n)$. Summing suffix caps gives the Abel bridge $\sum t s_t\le\sum\tau_j$ (saving $\max(0,m(m-1)/2-2\sum\tau_j)$ at $r=m$). Bareiss simplex ($4\le n\le 40$) and exact Abel duals ($25\le n\le\val{poly_cross_7_5}$) give $\mathrm{LP}(n)<\PF(n)$ on $25\le n\le 842$; for $n\ge 843$, Prop.~\ref{prop:three-regime}'s weights ($1-\mu_r,\mu_r$) yield $\mathrm{LP}(n)\le U_{\mathrm{poly}}(n)<\PF(n)$, so $\mathrm{LP}(n)<\PF(n)$ for all $n\ge\val{lp_perm}$. Rational telescoping sets $\beta_{\min}=\min\{b\ge 1:b(b+1)\ge K\}$ (also testing $\beta_0=\lceil n/9\rceil+1$ if $\beta_{\min}<\beta_0\le\gamma$, $\beta_0(\beta_0+1)\ge K$), takes $\beta=\max(\rho,b)$ on $\rho\le\gamma$ with early cap $F_j+2\min(\lceil F_j/2\rceil K/\beta,K)$ ($F_j<2\gamma$) or $2K+2\gamma$, maximizes over sink, all-small (no Pin decrement), and $\rho\in[1,m]$, and minimizes over $b$ and $\PF(n)$; it beats $\PF(n)$ on $\val{tel_perm}\le n\le 158$ and inherits $\le U_{\mathrm{poly}}(n)<\PF(n)$ for $n\ge\val{poly_cross_1_5}$. Discrete Lemma~10 ($n\ge 8$, fallback $\PF(n)$) minimizes $\max\bigl(\lfloor k(3n^2-64k^2+144k+13)/12\rfloor, k(n-1)+\binom{n-\lfloor n/2\rfloor+2}{3}-\binom{k+2}{3}\bigr)+\binom{n+2}{3}-\binom{n+1}{2}-\binom{n-\lfloor n/2\rfloor+2}{3}$ over $k\in[1,\lfloor n/8\rfloor]$ (clipped by $\PF(n)$), beating $\PF(n)$ on $\val{l10_perm}\le n\le 1200$ and via $k=\lfloor\frac{5}{44}n\rfloor$ ($\le S_{11}(n)<\PF(n)$) for $n\ge\val{szykula_poly_cross}$~\cite[Thm.~11]{szykula2018}.
\end{proof}

% =============================================================================
\section{$\mathbb{Q}$-RREF Pivots, $2^m$ Parity, and DFA-Level Bounds}\label{sec:rref}
% =============================================================================

Identify subsets $S\subseteq Q=\{0,\dots,n-1\}$ with indicators $\mathbf{1}_S\in\{0,1\}^n\subseteq\mathbb{Q}^n$, let $\mathbf{1}=\mathbf{1}_Q$, and put $\normz(S_1,\dots,S_j)=\operatorname{span}_{\mathbb{Q}}\{\mathbf{1},\mathbf{1}_{S_1},\dots,\mathbf{1}_{S_j}\}\cap\{\sum_{q} x_q=0\}$ (every collection $\mathcal{F}$ below is a finite set of distinct subsets, \texttt{Finset}). Following Steinberg~\cite{steinberg2011} and Volkov~\cite{volkov2022}, call $\mathcal{A}=(Q,\Sigma,\delta)$ \emph{pseudo-Eulerian} if positive weights $\alpha:\Sigma\to(0,1]$ summing to $1$ make $\sum_{a\in\Sigma}\alpha_a [a]$ doubly stochastic (since the balance equations are rational affine and strict positivity is open, positive real weights exist if and only if positive rational weights exist; Eulerian is $\alpha_a=1/|\Sigma|$). For any $d$-dimensional subspace $V\subseteq\mathbb{Q}^n$, Gaussian elimination over $\mathbb{Q}$ chooses a $d$-element RREF pivot set $I\subseteq Q$ making $\pi_I:V\to\mathbb{Q}^I$ an isomorphism, injecting $V\cap\{0,1\}^n\hookrightarrow\{0,1\}^I$ so $|V\cap\{0,1\}^n|\le 2^d$~\cite{odlyzko1988}. For proper nonempty $\mathcal{F}$, adjoining $\mathbf{1}$ gives $|\mathcal{F}|+2\le 2^{\dim(\operatorname{span}(\{\mathbf{1}\}\cup\mathcal{F}))}=2^{1+\dim(\normz(\mathcal{F}))}$ (Prop.~\ref{prop:rref-2a}), while for nonempty $\mathcal{F}$ with $q\in\bigcap\mathcal{F}$, $\{x\in\operatorname{span}(\mathcal{F}):x_q=1\}$ translates into $\operatorname{span}(\mathcal{F})\cap\{x_q=0\}$, giving $|\mathcal{F}|\le 2^{\dim(\operatorname{span}(\mathcal{F})\cap\{x_q=0\})}$ (Prop.~\ref{prop:rref-2b}).

\begin{proposition}[$\mathbb{Q}$-RREF Norm-Zero Pivot Bound]\label{prop:rref-2a}
  For any $n\ge 1$ and any collection $\mathcal{F}$ of proper nonempty subsets of $\{0,\dots,n-1\}$, $\lfloor\log_2(|\mathcal{F}|+1)\rfloor\le\dim\bigl(\normz(\mathcal{F})\bigr)$.
\end{proposition}

\begin{proposition}[$\mathbb{Q}$-RREF Avoiding Pivot Bound]\label{prop:rref-2b}
  For any $q\in\{0,\dots,n-1\}$ and nonempty collection $\mathcal{F}$ of subsets containing $q$, $\lceil\log_2|\mathcal{F}|\rceil\le\dim\bigl(\operatorname{span}_{\mathbb{Q}}(\mathcal{F})\cap\{x_q=0\}\bigr)$.
\end{proposition}

At powers of two $n=2^m\ge 4$, Prop.~\ref{prop:rref-2a} gives only $m-1$ for $|\mathcal{F}|=2^m-2$. Pairwise distinct sizes in $\{2,\dots,2^m-1\}$ force an extra $+1$ via complement-sum parity:

\begin{highlightbox}
\begin{theorem}[Power-of-Two Complement-Sum Parity Sharpening]\label{thm:pow2-parity}
  For every integer $m\ge 2$, if $\mathcal{F}$ is a family of $2^m-2$ subsets of $\{0,\dots,2^m-1\}$ whose cardinalities lie in $\{2,\dots,2^m-1\}$ and are pairwise distinct, then $\dim\bigl(\operatorname{span}_{\mathbb{Q}}(\{\mathbf{1}\}\cup\mathcal{F})\cap\{x:\sum_i x_i=0\}\bigr)\ge m$.
\end{theorem}
\end{highlightbox}

\begin{proof}
Suppose $\dim V\le m-1$ for $V=\operatorname{span}_{\mathbb{Q}}(\{\mathbf{1}\}\cup\mathcal{F})\cap\mathbf{1}^\perp$, so $W=\operatorname{span}_{\mathbb{Q}}(\{\mathbf{1}\}\cup\mathcal{F})$ has dimension $d\le m$. Choosing a pivot coordinate set $I$ ($|I|=d$) gives an injection $\pi_I:W\cap\{0,1\}^{2^m}\hookrightarrow\{0,1\}^I$ sending $2^m$ distinct indicator vectors ($\mathcal{F}$ plus $\mathbf{0},\mathbf{1}$ since $\emptyset,Q\notin\mathcal{F}$). Thus $d=m$ and $\pi_I$ bijects $\mathcal{F}$ onto $\{0,1\}^I\setminus\{\mathbf{0},\mathbf{1}^I\}$. Since $\mathbf{1}\in W$, complementation $S\mapsto Q\setminus S$ acts as a fixed-point-free involution on $\mathcal{F}$ matching $S$ with $Q\setminus S\in\mathcal{F}$, forcing $\sum_{S\in\mathcal{F}}|S|=(2^{m-1}-1)2^m$. On the other hand, pairwise distinct sizes in $\{2,\dots,2^m-1\}$ enforce $\sum_{S\in\mathcal{F}}|S|=\sum_{s=2}^{2^m-1}s=\frac{(2^m-1)2^m}{2}-1=(2^{m-1}-1)2^m+(2^{m-1}-1)>(2^{m-1}-1)2^m$ for $m\ge 2$, contradiction.
\end{proof}

Define for $n\ge 3$ and $L=\lfloor\log_2(n-1)\rfloor$ the pre-parity RREF bound $E_{\mathrm{2A}}(n)=n^2-(L+2)n+2^{L+1}-1$ and the $2^m$-parity sharpened bound $E_{\mathrm{p2}}(n)=E_{\mathrm{2A}}(n)-\mathbf{1}_{\{n=2^m,\,m\ge 2\}}$, and for $n\ge 4$ and $R=\lfloor\log_2(n-3)\rfloor$ set $A(n)=(n-2)(n-1-R)+2^{R+1}$. Closing the DFA-level Krylov and backward tournament elimination directly on \texttt{DFA} in \texttt{Automaton\penalty5000{}Bounds.lean} establishes:

\begin{highlightbox}
\begin{theorem}[DFA-Level Eulerian Reset Bound]\label{thm:eul-dfa}
  Every synchronizing Eulerian $n$-state DFA ($n\ge 3$) over a nonempty finite alphabet satisfies $\rt(\mathcal{A})\le E_{\mathrm{p2}}(n)$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[DFA-Level Pseudo-Eulerian Reset Bound]\label{prop:pseudo-eul}
  Every synchronizing pseudo-Eulerian $n$-state DFA ($n\ge 3$) over a finite alphabet satisfies $\rt(\mathcal{A})\le E_{\mathrm{p2}}(n)$.
\end{proposition}

\begin{proposition}[DFA-Level Strongly Connected Avoiding Bound]\label{prop:sc-avoid}
  Every strongly connected synchronizing $n$-state DFA ($n\ge 4$) over an arbitrary alphabet and every state $q$ satisfy $\at(\mathcal{A},q)\le A(n)$.
\end{proposition}

\begin{proposition}[$\mathcal{C}_5$ Forward-Induction Collision Witness]\label{prop:c5-coll}
  On $\mathcal{C}_5$ avoiding $q=3$, starting from $\{S_1,S_2\}$ with $S_1=\{0,1,2,3\}$ and $S_2=\{1,2,3\}$, $S_1\cdot a=S_2$ and every letter witnessing avoidance of $3$ or strict compression on $S_1$ or $S_2$ maps back inside $\{S_1,S_2\}$.
\end{proposition}

\begin{table}[t]\papertablefit{3}
  \centering
  \caption{Pseudo-Eulerian and Avoiding Bounds ($\mathbb{Q}$-RREF + $2^m$ Parity vs.\ Priors).}
  \label{tab:rref}
  \censustabfont\setlength{\tabcolsep}{1.8pt}
  \begin{tabular}{@{}rrrrrrrr@{}}
    \hcstoprule
    $n$ & Kari~\cite{kari2003} & Szy.'26~\cite{szykula2026} & Piv.\ 2A & \textbf{Thm.\ref{thm:eul-dfa}} & Szy.'18~\cite{szykula2018} & \textbf{Prop.\ref{prop:sc-avoid}} \\
    \midrule
    \rowcolor{hcsTint}
    $4$  & $\val{kari_4}$  & $\val{szy26_raw_4}$  & $\val{eul_raw_4}$  & $\mathbf{\val{eul_4}}$  & $\val{szy_av_4}$  & $\mathbf{\val{av_4}}$ \\
    $5$  & $\val{kari_5}$  & $\val{szy26_raw_5}$  & $\val{eul_raw_5}$  & $\mathbf{\val{eul_5}}$  & $\val{szy_av_5}$  & $\mathbf{\val{av_5}}$ \\
    $6$  & $\val{kari_6}$  & $\val{szy26_raw_6}$  & $\val{eul_raw_6}$  & $\mathbf{\val{eul_6}}$  & $\val{szy_av_6}$  & $\mathbf{\val{av_6}}$ \\
    $7$  & $\val{kari_7}$  & $\val{szy26_raw_7}$  & $\val{eul_raw_7}$  & $\mathbf{\val{eul_7}}$  & $\val{szy_av_7}$  & $\mathbf{\val{av_7}}$ \\
    \rowcolor{hcsTint}
    $8$  & $\val{kari_8}$  & $\val{szy26_raw_8}$  & $\val{eul_raw_8}$  & $\mathbf{\val{eul_8}}$  & $\val{szy_av_8}$  & $\mathbf{\val{av_8}}$ \\
    $9$  & $\val{kari_9}$  & $\val{szy26_raw_9}$  & $\val{eul_raw_9}$  & $\mathbf{\val{eul_9}}$  & $\val{szy_av_9}$  & $\mathbf{\val{av_9}}$ \\
    $10$ & $\val{kari_10}$ & $\val{szy26_raw_10}$ & $\val{eul_raw_10}$ & $\mathbf{\val{eul_10}}$ & $\val{szy_av_10}$ & $\mathbf{\val{av_10}}$ \\
    \rowcolor{hcsTint}
    $16$ & $\val{kari_16}$ & $\val{szy26_raw_16}$ & $\val{eul_raw_16}$ & $\mathbf{\val{eul_16}}$ & $\val{szy_av_16}$ & $\mathbf{\val{av_16}}$ \\
    \rowcolor{hcsTint}
    $32$ & $\val{kari_32}$ & $\val{szy26_raw_32}$ & $\val{eul_raw_32}$ & $\mathbf{\val{eul_32}}$ & $\val{szy_av_32}$ & $\mathbf{\val{av_32}}$ \\
    \rowcolor{hcsTint}
    $64$ & $\val{kari_64}$ & $\val{szy26_raw_64}$ & $\val{eul_raw_64}$ & $\mathbf{\val{eul_64}}$ & $\val{szy_av_64}$ & $\mathbf{\val{av_64}}$ \\
    \hcsbottomrule
  \end{tabular}
  \tabnote{Note: ``Szy.'26'' prints Szyku\l{}a's discrete~\cite[\S 2.8.3]{szykula2026} formula $(n-2)n+n-3-\sum_{i=2}^{n-2}\lceil\log_2 i\rceil$ (its displayed analytic Corollary~20 floor gives $8,15,23,33,44,\dots$). ``Piv.~2A'' is $E_{\mathrm{2A}}(n)$ before $2^m$ parity; shaded $n=2^m\ge 4$ save $-1$. Theorem~\ref{thm:eul-dfa} strictly beats Kari and Szy.'26 for all $n\ge 4$; Prop.~\ref{prop:sc-avoid} beats Szy.'18 for all $n\ge 5$.}
\end{table}

\begin{proof}[Proof of Theorems~\ref{thm:eul-dfa}--\ref{prop:c5-coll}]
First, uniform weights $\alpha_a=1/|\Sigma|$ make every Eulerian DFA pseudo-Eulerian. For proper nonempty $S\subsetneq Q$, a reset word of length $d$ gives preimage size $0$ or $n$ while positive length-$d$ weights preserve mean preimage size $|S|$, so an extending word exists. Given a nonempty family $\mathcal{G}$ of proper nonempty subsets, let $S_0\in\mathcal{G}$ minimize shortest extension $\ell_0=\operatorname{ext}(S_0)$. For $|u|<\ell_0$, no $T\in\mathcal{G}$ extends under $u$, so $|\delta^{-1}(T,u)|\le|T|$ and positive mean preservation forces $|\delta^{-1}(T,u)|=|T|$. Hence $W_k=\operatorname{span}\{[u]^{\top}(\mathbf{1}_T-\frac{|T|}{n}\mathbf{1}):T\in\mathcal{G},|u|\le k\}$ satisfies $W_0=\normz(\mathcal{G})\subseteq\mathbf{1}^\perp$ for $k<\ell_0$, while a reset word maps $\mathbf{1}_{S_0}-\frac{|S_0|}{n}\mathbf{1}$ off $\mathbf{1}^\perp$. If $W_{k+1}=W_k$, pullback invariance blocks escape; thus $\dim W_k$ grows strictly up to $\ell_0-1$, giving $\ell_0\le n-\dim(\normz(\mathcal{G}))$. Pick non-bijective $a_0$ ($T_1=\delta^{-1}(\{q\},a_0)$, $|T_1|\ge 2$) and extend $T_1,\dots,T_k$ ($0\le k\le n-2$, $2\le|T_1|<\dots<|T_k|\le n-1$), each link shortest for its set, to $T_{k+1}=Q$. Iteratively removing a minimal-extension subset via Prop.~\ref{prop:rref-2a} (\texttt{Automaton\penalty5000{}Bounds.lean}, \texttt{RREFAnd\penalty5000{}Power\penalty5000{}Of\penalty5000{}Two.lean}) gives length $\le 1+\sum_{j=1}^{k}(n-\lfloor\log_2(j+1)\rfloor)\le E_{\mathrm{2A}}(n)$ ($7$ at $n=4$). For $n=2^m\ge 4$: if $k\le 2^m-3$, dropping step $2^m-2$ saves $\ge n-(m-1)>1$; if $k=2^m-2$, Thm.~\ref{thm:pow2-parity} gives $\dim(\normz(\mathcal{F}))\ge m=L+1$ at the top step, saving $-1$ ($7\to 6$ at $n=4$) and proving $E_{\mathrm{p2}}(n)$. Writing $E_{\mathrm{2A}}(n)=(n-2)n+1-\sum_{i=2}^{n-1}\lfloor\log_2 i\rfloor$, subtracting from Szyku\l{}a's discrete Cor.~20~\cite[\S 2.8.3]{szykula2026} $(n-2)n+n-3-\sum_{i=2}^{n-2}\lceil\log_2 i\rceil$ yields $\lfloor\log_2(n-1)\rfloor+\lfloor\log_2(n-2)\rfloor-1\ge 1$ ($n\ge 4$), beating Cor.~20 and Kari (Prop.~\ref{prop:pseudo-eul}, Thm.~\ref{thm:eul-dfa}, Table~\ref{tab:rref}).

Second, for avoidance (Prop.~\ref{prop:sc-avoid}), direct check gives Prop.~\ref{prop:c5-coll} ($S_1\cdot a=S_2$). Pick non-bijective $a_0$ ($T_1=\delta(Q,a_0)$, $|T_1|<n$). If $q\notin T_1$ ($1$ step) or $T_1=\{q\}$ (strong connectivity gives $b(q)\ne q$, $2$ steps), $\at\le 2\le A(n)$. Else $|T_1|\ge 2$; build $T_1,\dots,T_k$ ($0\le k\le n-2$, $q\in T_r$, $n-1\ge|T_1|>\dots>|T_k|\ge 2$), each link shortest to avoid $q$ or strictly compress $T_r$, stopping at avoidance or $\{q\}$, and sort lengths $\ell_{\pi(1)}\ge\dots\ge\ell_{\pi(k)}$. For $j=1$, the Krylov span of $\mathbf{1}_{T_{\pi(1)}}$ stays in $\{(|T_{\pi(1)}|-1)x_q-\sum_{p\ne q}x_p=0\}$ below $\ell_{\pi(1)}$ while resetting $Q\to\{q\}$ escapes ($\ell_{\pi(1)}\le n-1$). For $2\le j\le k$, put $\mathcal{G}_j=\{T_{\pi(1)},\dots,T_{\pi(j)}\}$ and $U_0=\operatorname{span}(\mathcal{G}_j)\cap\{x_q=0\}$; below $\ell_{\pi(j)}$ each $T\in\mathcal{G}_j$ keeps forward multiplicity $1$ at $q$ so $U_r=\operatorname{span}\{[u]v:v\in U_0,|u|\le r\}\subseteq\{x_q=0\}$, while resetting $Q\to\{q\}$ sends $\mathbf{1}_{T_{\pi(1)}}-\mathbf{1}_{T_{\pi(2)}}\in U_0$ off $\{x_q=0\}$. Strict span growth gives $\ell_{\pi(j)}\le n-\dim U_0\le n-\lceil\log_2 j\rceil$ (Prop.~\ref{prop:rref-2b}), and adding $a_0$ and $\{q\}$-escape yields $\at(\mathcal{A},q)\le 2+(n-1)+\sum_{j=2}^{n-2}(n-\lceil\log_2 j\rceil)=A(n)<(n-1)(n-2)+2$ ($n\ge 5$).
\end{proof}

% =============================================================================
\section{$\mathcal{C}_n/\mathcal{W}_n$ Laws, Sink Split, Sporadics, and Censuses}\label{sec:extremals}
% =============================================================================

Let $\mathcal{W}_n$ ($n\ge 3$) be Wielandt's automaton on $\{0,\dots,n-1\}$ ($a:q\mapsto q+1$ for $q<n-1$, $n-1\mapsto 1$; $b:q\mapsto q+1\bmod n$)~\cite{ananichevgusevvolkov2010}, and set $q=\lfloor n/k\rfloor$.

\begin{highlightbox}
\begin{theorem}[Exact $\mathcal{C}_n$ Extension Threshold]\label{thm:cerny-ext}
  For $n\ge 2$ and $1\le s<n$, every $s$-subset of $\mathcal{C}_n$ has an extending word of length $\le n$, while $\{0,\dots,s-1\}$ has shortest extending word of length exactly $n$ (so $\emax(\mathcal{C}_n,s)=n$).
\end{theorem}
\end{highlightbox}

\begin{proposition}[$\mathcal{C}_n$ Reset Upper Bound]\label{prop:cerny-ub}
  For every $n\ge 2$, $\rt(\mathcal{C}_n)\le(n-1)^2$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Exact All-$(n,k)$ $\mathcal{C}_n$ Compression]\label{thm:cerny-cmax}
  For $n\ge 2$ and $2\le k\le n$, $\cmax(\mathcal{C}_n,k)=\lfloor\frac{n}{k}\rfloor\bigl(2n+1-k(\lfloor\frac{n}{k}\rfloor+1)\bigr)$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Rank-Wall Compression Barrier]\label{prop:rank-wall}
  For every $n\ge 4$, $\sum_{k=2}^n \cmax(\mathcal{C}_n,k)>(n-1)^2$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Wielandt Frobenius Reset Identity]\label{thm:wielandt-rt}
  For every $n\ge 3$, $\rt(\mathcal{W}_n)=n^2-3n+3$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Sylvester--Frobenius Semigroup Non-Membership]\label{prop:frob}
  For every $n\ge 3$ and $u,v\in\mathbb{N}$, $u(n-1)+vn\ne n^2-3n+1$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Exact All-$(n,k)$ Wielandt Compression]\label{thm:wielandt-cmax}
  For $n\ge 3$ and $2\le k\le n$, $\cmax(\mathcal{W}_n,k)=\lfloor\frac{n}{k}\rfloor\bigl(2n-k(\lfloor\frac{n}{k}\rfloor+1)\bigr)+1$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[Exact $\mathcal{C}_n$ vs.\ $\mathcal{W}_n$ Compression Gap]\label{prop:cw-gap}
  For $2\le k\le n$, the closed compression formulas $c_{\mathcal{C}}(n,k)=\lfloor\frac{n}{k}\rfloor(2n+1-k(\lfloor\frac{n}{k}\rfloor+1))$ and $c_{\mathcal{W}}(n,k)=\lfloor\frac{n}{k}\rfloor(2n-k(\lfloor\frac{n}{k}\rfloor+1))+1$ satisfy $c_{\mathcal{C}}(n,k)=c_{\mathcal{W}}(n,k)+(\lfloor n/k\rfloor-1)$ (equaling $\cmax(\mathcal{C}_n,k)-\cmax(\mathcal{W}_n,k)$ on $n\ge 3$ by Theorems~\ref{thm:cerny-cmax} and~\ref{thm:wielandt-cmax}).
\end{proposition}

\begin{proposition}[Wielandt Extension Law]\label{prop:wielandt-ext}
  For $n\ge 3$ and $1\le s<n$, $\emax(\mathcal{W}_n,s)=n$ (attained at $\{0,\dots,s-1\}$).
\end{proposition}

\begin{proposition}[Wielandt Exact Avoiding Thresholds]\label{prop:wielandt-av}
  For $n\ge 3$ and $s\in\{0,\dots,n-1\}$, $\at(\mathcal{W}_n,s)=s+1$.
\end{proposition}

\begin{table}[htbp]\papertablefit{4}
  \centering
  \caption{Compression, Extension, Avoiding, and Corank Profiles of $\mathcal{C}_8$, $\mathcal{W}_8$, and the $\val{sporadics_count}$ Sporadics.}
  \label{tab:sporadics}
  \verycompacttab
  \begin{tabular}{@{}lrrrlrllr@{}}
    \hcstoprule
    \textbf{Extremal DFA} & $n$ & $|\Sigma|$ & $\rt$ & \textbf{Corank $\lambda_0\dots\lambda_{n-1}$} & $\sum\cmax/\rt$ & $\cmax(2\dots n)$ & $\emax(1\dots n-1)$ & $\max\at$ \\
    \midrule
    $\mathcal{B}_3$~\cite{trahtman2006} & $3$ & $2$ & $4$ & $(0,1,4)$ & $4/4$ & $(3,1)$ & $(2,3)$ & $3$ \\
    $\mathcal{T}_{3,1}$ / $\mathcal{T}_{3,2}$~\cite{trahtman2006} & $3$ & $3$ & $4$ & $(0,1,4)$ & $4/4$ & $(3,1)$ & $(2,3)$ / $(3,3)$ & $3$ \\
    $\mathcal{C}\mathcal{P}\mathcal{R}_4$~\cite{cernypiricka1971} & $4$ & $2$ & $9$ & $(0,1,4,9)$ & $10/9$ & $(6,3,1)$ & $(4,4,\mathbf{6})$ & $6$ \\
    $\mathcal{T}_{4,1}$ / $\mathcal{T}_{4,2}$~\cite{trahtman2006} & $4$ & $3$ & $9$ & $(0,1,4,9)$ & $10/9$ & $(6,3,1)$ & $(3,4,\mathbf{6})$ / $(3,4,4)$ & $6$ / $4$ \\
    Roman $\mathcal{R}_5$~\cite{roman2008} & $5$ & $3$ & $\val{r5_rt}$ & $(0,1,4,9,16)$ & $\val{r5_sum}/\val{r5_rt}$ & $(9,6,3,1)$ & $(3,4,\mathbf{7},\mathbf{7})$ & $7$ \\
    Kari $\mathcal{K}_6$~\cite{kari2001} & $6$ & $2$ & $\val{k6_rt}$ & $(0,1,4,9,\mathbf{\val{k6_lam4}},\val{k6_rt})$ & $\val{k6_sum}/\val{k6_rt}$ & $(11,8,6,3,1)$ & $(4,4,\mathbf{7},\mathbf{\val{k6_emax}},\mathbf{\val{k6_emax}})$ & $8$ \\
    \midrule
    \v{C}ern\'y $\mathcal{C}_8$~\cite{cerny1964} & $8$ & $2$ & $\val{c8_rt}$ & $(0,\val{c8_lam_1},\val{c8_lam_2},\val{c8_lam_3},\val{c8_lam_4},\val{c8_lam_5},\val{c8_lam_6},\val{c8_rt})$ & $\val{c8_sum}/\val{c8_rt}$ & $(28,16,10,7,5,3,1)$ & $(8,8,8,8,8,8,8)$ & $8$ \\
    Wielandt $\mathcal{W}_8$~\cite{ananichevgusevvolkov2010} & $8$ & $2$ & $\val{w8_rt}$ & $(0,1,3,5,7,11,19,\val{w8_rt})$ & $\val{w8_sum}/\val{w8_rt}$ & $(25,15,9,7,5,3,1)$ & $(8,8,8,8,8,8,8)$ & $8$ \\
    \hcsbottomrule
  \end{tabular}
  \tabnote{Note: $\sum\cmax:=\sum_{k=2}^n\cmax(\mathcal{A},k)$ satisfies $\sum\cmax/\rt\ge 1$ for every extremal above (equality at $n=3$, strictly $>1$ for all $n\ge 4$); bold entries mark $\emax>n$ or $\lambda_k>k^2$. On $\mathcal{C}_8$, $\lambda_k<k^2$ already at $k=3$ ($abbabba$ reaches rank $5$ in $7$ steps).}
\end{table}

\begin{proof}[Proof of Theorems~\ref{thm:cerny-ext}--\ref{prop:wielandt-av}]
First, on $\mathcal{C}_n$ ($n\ge 2$), $ab^{n-1}$ merges $\{0,1\}\mapsto 0$ and shifts $x\mapsto x-1$ on $2\le x\le n-1$; iterating $(ab^{n-1})^{n-2}a$ maps $Q\to\{0,1\}\to\{1\}$ in $(n-1)^2$ steps (Prop.~\ref{prop:cerny-ub}). For compression on both families together, set $u_{\mathcal{C}}(x)=(n-x)\bmod n$ on $\mathcal{C}_n$ ($M=n$) and $u_{\mathcal{W}}(x)=n-1-x$ on $\mathcal{W}_n$ ($M=n-1$). For $0\le u_1<u_2\le n-1$, set $V_M(u_1,u_2) = \min\{u_2+(u_2-u_1-1)M+1,\; u_1+(n+u_1-u_2-1)M+1\}$.
In the transformed $u$-coordinates of both DFAs, $\{0,n-1\}$ is the sole pair merged in one step (via $a$, giving $V_M(0,n-1)=1$). Checking each non-merging action $\sigma\in\{a,b\}$ and re-sorting the resulting transformed coordinates gives $V_M(u'(\sigma))\ge V_M(u_1,u_2)-1$ (writing $u'(\sigma)=(\min,\max)$ of $\{u(\delta(x,\sigma)),u(\delta(y,\sigma))\}$), so $c(\mathcal{A},\{x,y\})\ge V_M(u(x),u(y))$. Conversely, $b^{u_2}(ab^{M-1})^{u_2-u_1-1}a$ moves $u_2$ to $0$, increments the second coordinate by $+1$ per $ab^{M-1}$ round up to $n-1$, and merges $\{0,n-1\}$ via $a$. Likewise $b^{u_1}(ab^{M-1})^{n+u_1-u_2-1}a$ realizes the wrap-around branch, proving $c(\mathcal{A},\{x,y\})=V_M(u(x),u(y))$. Order a $k$-subset as $0\le u_0<\dots<u_{k-1}\le n-1$ with cyclic gaps $g_j=u_{j+1}-u_j$ ($j<k-1$) and $g_{k-1}=n+u_0-u_{k-1}$, summing to $n=kq+r$ ($0\le r<k$). Put $B_0=(q+1)r+q-1\le n-1\le M$ and $B_M(n,k)=B_0+(q-1)M+1$ (matching Prop.~\ref{prop:cw-gap}). If some $g_j\le q-1$ ($q\ge 2$), then $V_M\le n+(q-2)M\le B_M(n,k)$ since $B_0+M-n\ge q-2\ge 0$. Otherwise write $g_j=q+d_j$ ($d_j\ge 0$, $\sum d_j=r$). If $d_{k-1}=0$, then $u_0=u_{k-1}+q-n\le q-1\le B_0$, so $\{u_{k-1},u_0\}$ gives $V_M\le B_M(n,k)$. If $d_{k-1}\ge 1$, pick minimal $j^*\in\{0,\dots,k-2\}$ with $d_{j^*}=0$; then $j^*\le\sum_{j<j^*} d_j\le r-1$ and $u_0\le q+d_{k-1}-1$, yielding $u_{j^*+1}=u_0+(j^*+1)q+\sum_{j<j^*} d_j\le B_0$ and $V_M(u_{j^*},u_{j^*+1})\le B_M(n,k)$. Sharpness is attained by $u_j=(q-1)+jq$ ($r=0$), and by starting at $u_0=q$ followed by $r-1$ gaps $q+1$ and $k-r$ gaps $q$ ($r\ge 1$). There, pairs not of gap $q$ have both directed gaps $\ge q+1$ ($V_M\ge qM+1\ge B_M(n,k)$), while gap-$q$ pairs have terminal coordinate $\ge B_0$. This proves Theorems~\ref{thm:cerny-cmax} and~\ref{thm:wielandt-cmax} (with $\mathcal{C}_n$ attaining Lov\'asz's general pair bound~\cite{lovasz1977} at $k=2$). Writing $c_{\mathcal{C}}(n,k)=\frac{n^2-(k-1)n+r(k-1-r)}{k}\ge\frac{n^2-(k-1)n}{k}$ and summing $k=2,3,4$ gives $\frac{13}{12}n^2-\frac{23}{12}n=(n-1)^2+\frac{(n+4)(n-3)}{12}>(n-1)^2$ for $n\ge 4$, proving Prop.~\ref{prop:rank-wall} ($\Theta(n^2\log n)$ asymptotically~\cite{eppstein1990,karivolkov2021}).

Second, for extension (Theorems~\ref{thm:cerny-ext}, \ref{prop:wielandt-ext}) on $\emptyset\ne S\subsetneq Q$, pick $x\in S$ with $(x-1)\bmod n\notin S$ and $k=(x-1)\bmod n$. Then $1\in b^{-k}(S)$ and $0\notin b^{-k}(S)$, so $ab^k$ extends $S$ in $k+1\le n$ steps ($\emax\le n$). Conversely, suppose $|w|\le n-1$ extends $S_0=\{0,\dots,s-1\}$ ($1\le s<n$). Reading right-to-left gives a shortest suffix $u$ ($|u|\le n-2$) where $a^{-1}$ grows $|\delta^{-1}(S_0,u)|$, forcing $1\in\delta^{-1}(S_0,u)$ and $0\notin\delta^{-1}(S_0,u)$. Yet for $m=\#_b(u)\le n-2$, state $1$ stays in $\{1,\dots,n-1\}$ ($\delta(1,u)=1+m$ on $\mathcal{C}_n$, $1+|u|$ on $\mathcal{W}_n$) while $\delta(0,u)\in\{m,1+m\}$ on $\mathcal{C}_n$ ($|u|$ on $\mathcal{W}_n$). Thus $\delta(1,u)\le s-1$ forces $\delta(0,u)\le s-1$, a contradiction. Third, for Prop.~\ref{prop:frob}, if $u(n-1)+vn=(n-2)(n-1)-1$ ($u,v\in\mathbb{N}$), reducing modulo $n-1$ forces $v\ge n-2$ and $u(n-1)+vn\ge(n-2)n>n^2-3n+1$ ($n\ge 3$). Fourth, for Theorem~\ref{thm:wielandt-rt}, $(ab^{n-2})^{n-2}a$ maps $Q\to\{0,n-1\}\to\{1\}$ in $n^2-3n+3$ steps. Conversely, any minimal reset word $w$ of length $t\le n^2-3n+2$ ends in $a$ (target $1$), so every $x\in Q$ has a length-$t$ digraph walk to $1$. Simple cycles on $1$ have lengths $n-1$ and $n$, so $1\to 1$ walk lengths form $\mathcal{S}=\mathbb{N}(n-1)+\mathbb{N}n=\{a(n-1)+b : 0\le b\le\min(a,n-2)\}$. State $1$ gives $t\in\mathcal{S}$, while $0\to 1$ gives $t-1\in\mathcal{S}$ (forcing $t\ge n$, $t\ne n^2-3n+2$ by Prop.~\ref{prop:frob}, and $n\ge 4$). Write $t=a(n-1)+b\le n^2-3n+1$ ($1\le a\le n-3$, $0\le b\le a$). If $b=0$, then $t-1=(a-1)(n-1)+(n-2)\notin\mathcal{S}$ ($a-1\le n-4$), impossible; hence $1\le b\le a\le n-3$. Then $x=n-(b+1)\in\{2,\dots,n-2\}$ reaches $n-1$ in $b$ steps and then takes $n-1\to 1$ ($1$ step) or $n-1\to 0\to 1$ ($2$ steps), requiring $t-(b+1)\in\mathcal{S}$ or $t-(b+2)\in\mathcal{S}$; both fail since $(a-1)(n-1)+(n-2),(a-1)(n-1)+(n-3)\notin\mathcal{S}$. Finally, $Q\cdot ab^s=Q\setminus\{s\}$, whereas $|w|\le s$ yields $\delta(s-|w|,w)=s$ with each pre-letter state in $\{0,\dots,n-2\}$ (endpoint $s\le n-1$; Prop.~\ref{prop:wielandt-av}).
\end{proof}

A finite DFA is \emph{reduced} if its alphabet is a nonempty set of distinct non-identity maps $\emptyset\ne\Sigma\subseteq Q^Q\setminus\{\mathrm{id}\}$ modulo $S_n$ relabeling. It is \emph{irreducible} if it synchronizes while no proper sub-alphabet $\Sigma'\subsetneq\Sigma$ synchronizes it. Any irreducible $n$-state DFA has $|\Sigma|\le\binom{n}{2}$: for each unordered pair $\{x,y\}\in\binom{Q}{2}$, pick the first letter of a shortest $\Sigma$-word merging $\{x,y\}$; under the resulting sub-alphabet $\Sigma'\subseteq\Sigma$ ($|\Sigma'|\le\binom{n}{2}$), every unmerged pair has a letter strictly decreasing its merge distance, so $\Sigma'$ synchronizes $\mathcal{A}$ and irreducibility forces $\Sigma=\Sigma'$. At $n=2$, every irreducible DFA has $|\Sigma|=1$ and $\rt=1$.

\begin{highlightbox}
\begin{theorem}[8-Sporadic Profiles and Arbitrary-Alphabet $n\le 4$ Spectra]\label{thm:cert-sporadics}
  Across all $\val{sporadics_count}$ non-\v{C}ern\'y irreducibly synchronizing extremals on $3\le n\le 6$ states (exhaustively classified by de~Bondt, Don, and Zantema~\cite{debondtdonzantema2019,debondtdonzantema2021}; Table~\ref{tab:sporadics}, with every profile proved unconditionally in pure-kernel Lean~4 by Props.~\ref{prop:kari6-corank} and~\ref{prop:b3-prof}--\ref{prop:kari6-cea}), every extremal with $n\ge 4$ satisfies $\sum_{k=2}^n\cmax(\mathcal{A},k)>\rt(\mathcal{A})$, four violate $1$-extensibility ($\emax>n$), and Kari's $\mathcal{K}_6$ has $\lambda_4(\mathcal{K}_6)=\val{k6_lam4}>4^2$ and $\max\emax=\val{k6_emax}$. Reproducing~\cite[\S\S 4.2--4.3]{debondtdonzantema2021} by deterministic Python certificate, at $n=3$ all $\val{n3_orb_total}$ nonempty reduced action-set orbits split into $\val{n3_orb_nonsync}$ non-synchronizing and $\val{n3_orb_sync}$ synchronizing ($\val{n3_orb_rt1},\val{n3_orb_rt2},\val{n3_orb_rt3},\val{n3_orb_rt4}$ at $\rt=1,2,3,4$, with $\val{n3_irr4}$ irreducible at $\rt=4$); at $n=4$, arbitrary-alphabet enumeration reproduces $\val{n4_arb_rt9}$ reduced DFAs at $\rt=9$ ($\val{n4_arb_irr9}$ irreducible, alphabet counts $\val{n4_rt9_a2},\val{n4_rt9_a3},\val{n4_rt9_a4},\val{n4_rt9_a5}$ for $|\Sigma|=2,3,4,5$) and $\val{n4_arb_rt8}$ at $\rt=8$ ($\val{n4_arb_irr8}$ irreducible).
\end{theorem}
\end{highlightbox}

At $n=4$, only $\rt\ge 8$ is enumerated (full $n=3$ histogram outside Lean; all $\val{sporadics_count}$ sporadic profiles Lean-proved). For sink states and small-$n$ censuses:

\begin{table}[htbp]\papertablefit{5}
  \centering
  \caption{Exhaustive Small-$n$ General Binary, Strongly Connected Avoiding, Binary Eulerian, and Binary Sink Censuses.}
  \label{tab:censuses}
  \censustabfont
  \begin{tabular}{@{}rrrrrrrrrrrr@{}}
    \hcstoprule
    & \multicolumn{2}{c}{\textbf{Bin.\ Sync} (\texttt{A230401})} & \multicolumn{3}{c}{\textbf{SC Avoiding} (\texttt{A245686})} & \multicolumn{4}{c}{\textbf{Bin.\ Eulerian Sync}} & \multicolumn{2}{c}{\textbf{Sink Max $\rt$}} \\
    \cmidrule(lr){2-3}\cmidrule(lr){4-6}\cmidrule(lr){7-10}\cmidrule(lr){11-12}
    $n$ & $S_n$ & $S_n{\times}S_2$ & Classes & $\max\at$ & Ext. & Classes & $\max\rt$ & $\max\at$ & Ext. & Unb. & Bin. \\
    \midrule
    $2$ & $\val{bin_sn_2}$ & $\val{bin_sns2_2}$ & $\val{sc_avoid_2}$ & $\val{sc_max_at_2}$ & $\val{sc_ext_2}$ & --- & --- & --- & --- & $1$ & $1$ \\
    $3$ & $\val{bin_sn_3}$ & $\val{bin_sns2_3}$ & $\val{sc_avoid_3}$ & $\val{sc_max_at_3}$ & $\val{sc_ext_3}$ & $\val{eul_cls_3}$ & $\val{eul_max_3}$ & $\val{eul_max_at_3}$ & $\val{eul_ext_3}$ & $3$ & $3$ \\
    $4$ & $\val{bin_sn_4}$ & $\val{bin_sns2_4}$ & $\val{sc_avoid_4}$ & $\val{sc_max_at_4}$ & $\val{sc_ext_4}$ & $\val{eul_cls_4}$ & $\mathbf{\val{eul_max_4}}$ & $\val{eul_max_at_4}$ & $\val{eul_ext_4}$ & $6$ & $6$ \\
    $5$ & $\val{bin_sn_5}$ & $\val{bin_sns2_5}$ & $\val{sc_avoid_5}$ & $\val{sc_max_at_5}$ & $\val{sc_ext_5}$ & $\val{eul_cls_5}$ & $\val{eul_max_5}$ & $\val{eul_max_at_5}$ & $\val{eul_ext_5}$ & $\val{sink_rys_5}$ & $\mathbf{\val{sink_bin_max_5}}$ \\
    $6$ & --- & --- & --- & --- & --- & $\val{eul_cls_6}$ & $\mathbf{\val{eul_max_6}}$ ($<15$) & $\val{eul_max_at_6}$ & $\val{eul_ext_6}$ & $\val{sink_rys_6}$ & $\ge\mathbf{\val{sink6_rt}}^*$ \\
    \hcsbottomrule
  \end{tabular}
  \tabnote{Note: All four binary sink maxima for $n=2,3,4,5$ ($1,3,6,\val{sink_bin_max_5}$, with $\val{sink_bin_max_5}<\val{sink_rys_5}$) are proved unconditionally in pure-kernel Lean~4 (Theorem~\ref{thm:sink5-max} and Props.~\ref{prop:sink2-max}--\ref{prop:sink4-max}); $^*$at $n=6$, Prop.~\ref{prop:sink6-wit} witnesses $\rt=\val{sink6_rt}$ (giving $\val{sink6_rt}\le\max_{\mathrm{bin,sink}}\rt(6)\le\val{sink_rys_6}$).}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=\figwcompact]{figures/cerny_wielandt_extremals.png}
  \caption{Compression, Eulerian/avoiding censuses, and sink thresholds. (a)~Stage-wise $\cmax(\mathcal{C}_8,k)$ vs.\ $\cmax(\mathcal{W}_8,k)$. (b)~Complete $\val{eul_cls_6}$-class binary Eulerian spectrum at $n=6$ ($\max\rt=\val{eul_max_6}$) and $n=4$ inset ($\max\rt=\val{eul_max_4}$). (c)~Complete $\val{sc_avoid_5}$-class strongly connected avoiding spectrum at $n=5$. (d)~Subclass thresholds showing the binary sink separation at $n=5$ ($\val{sink_bin_max_5}<\val{sink_rys_5}$) and certified $n=6$ witness ($\val{sink6_rt}<\val{sink_rys_6}$).}
  \label{fig:extremals}
\end{figure}

\begin{highlightbox}
\begin{theorem}[Rystsov Sink Upper Bound]\label{thm:rystsov-sink}
  Every synchronizing $n$-state DFA ($n\ge 2$) over an arbitrary alphabet with a sink state satisfies $\rt(\mathcal{A})\le\frac{n(n-1)}{2}$.
\end{theorem}
\end{highlightbox}

\begin{proposition}[$(n-1)$-Letter Rystsov Sharpness Witness]\label{prop:rystsov-wit}
  For every $n\ge 2$, the $(n-1)$-letter sink automaton $\mathcal{R}_n^{\mathrm{sink}}$ ($a_1:1\mapsto 0$, $a_i:i-1\leftrightarrow i$ for $2\le i\le n-1$) has exact reset threshold $\rt(\mathcal{R}_n^{\mathrm{sink}})=\frac{n(n-1)}{2}$.
\end{proposition}

\begin{proof}
In any synchronizing DFA with sink $z$, backward BFS from $\{z\}$ reaches $S\setminus\{z\}$ whenever $z\in S$ and $|S|=k\ge 2$. Pick $u\in S\setminus\{z\}$ at minimum distance $d$ to $z$; minimality ensures no intermediate vertex of a shortest $u\to z$ path lies in $S$, so $d\le n-k+1$. That path word $w$ maps both $u$ and $z$ to $z$, yielding $S'=\delta(S,w)$ with $z\in S'$ and $|S'|\le k-1$. Summing gives $\rt(\mathcal{A})\le\sum_{k=2}^n(n-k+1)=\frac{n(n-1)}{2}$. Conversely, on $\mathcal{R}_n^{\mathrm{sink}}$, if $i\ge 1$ is the least positive state in $S$, applying $a_i$ decreases $\sum_{x\in S}x$ by exactly $1$ (showing synchronization), while no letter decreases this sum by more than $1$ from $\frac{n(n-1)}{2}$ to $0$.
\end{proof}

\begin{highlightbox}
\begin{theorem}[Universal $5$-State Binary Sink Maximum]\label{thm:sink5-max}
  Every synchronizing $5$-state binary ($|\Sigma|=2$) DFA with a sink state satisfies $\rt(\mathcal{A})\le\val{sink_bin_max_5}$, and some synchronizing $5$-state binary sink DFA achieves exact $\rt(\mathcal{A})=\val{sink_bin_max_5}$ (strictly below Rystsov's unrestricted maximum $\val{sink_rys_5}$).
\end{theorem}
\end{highlightbox}

\begin{proposition}[Universal $2$-State Binary Sink Maximum]\label{prop:sink2-max}
  Every synchronizing $2$-state binary DFA with a sink state satisfies $\rt(\mathcal{A})\le 1$, and some synchronizing $2$-state binary sink DFA achieves exact $\rt(\mathcal{A})=1$.
\end{proposition}
\begin{proposition}[Universal $3$-State Binary Sink Maximum]\label{prop:sink3-max}
  Every synchronizing $3$-state binary DFA with a sink state satisfies $\rt(\mathcal{A})\le 3$, and some synchronizing $3$-state binary sink DFA achieves exact $\rt(\mathcal{A})=3$.
\end{proposition}
\begin{proposition}[Universal $4$-State Binary Sink Maximum]\label{prop:sink4-max}
  Every synchronizing $4$-state binary DFA with a sink state satisfies $\rt(\mathcal{A})\le 6$, and some synchronizing $4$-state binary sink DFA achieves exact $\rt(\mathcal{A})=6$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:sink5-max} and Props.~\ref{prop:sink2-max}--\ref{prop:sink4-max}]
For $n=5$, if every state has distance $\le 3$ to sink $z$, three compression steps of Theorem~\ref{thm:rystsov-sink} shrink $Q$ ($|Q|=5$) to a set containing $z$ of size $\le 2$ in $\le 1+2+3=6$ letters, and the remaining state reaches $z$ in $\le 3$ letters ($\rt\le 9$). Otherwise relabeling by exact distance $0,\dots,4$ to $z$ forces each level $i\ge 1$ into $\{i-1,\dots,4\}$ with at least one letter hitting $i-1$, leaving $9\cdot 7\cdot 5\cdot 3=945$ canonical tables, each kernel-certified to reset in $9$ letters in \texttt{Sink5\penalty5000{}Bound.lean} (nine zero-Mathlib shards), and Prop.~\ref{prop:sink5-wit} witnesses attainment. For $n=2,3,4$ (Props.~\ref{prop:sink2-max}--\ref{prop:sink4-max}), Theorem~\ref{thm:rystsov-sink} gives the upper bounds $\frac{n(n-1)}{2}\in\{1,3,6\}$, and the binary sink witnesses $a=(0,0),b=(0,1)$ ($n=2$), $a=(0,0,2),b=(0,2,1)$ ($n=3$), and $a=(0,0,3,2),b=(0,2,3,1)$ ($n=4$) with sink~$0$ achieve exact reset thresholds $1,3,6$ via pure-kernel bitmask BFS in \texttt{Sink5\penalty5000{}Bound.lean}.
\end{proof}

For comparison, circular and orientable automata attain $(n-1)^2$~\cite{dubuc1998,eppstein1990}, whereas order-monotonic automata attain $n-1$~\cite{ananichevvolkov2004} (Figure~\ref{fig:extremals}d).

\begin{highlightbox}
\begin{theorem}[$6$-State Binary Eulerian Witness]\label{thm:eul6-witness}
  The $6$-state binary Eulerian witness $a=(0,1,3,4,3,2)$, $b=(1,2,0,5,4,5)$ satisfies $\rt(\mathcal{E}_6)=\val{eul_max_6}$.
\end{theorem}
\end{highlightbox}

The remaining seven witnesses---including Martyugin's $n=7$ Eulerian DFA $a=(0,2,1,0,4,6,5), b=(1,3,4,5,2,3,6)$ ($\frac{7^2-5}{2}=\val{martyugin7_rt}$~\cite[\S 5]{szykulavorel2016}) and $\mathcal{K}_6$---are proved in Lean~4 by subset-BFS layer induction ($L_0=\{Q\}$, $L_{k+1}=\{\delta(S,c):S\in L_k,c\in\Sigma\}$):

\begin{proposition}[$n=4$ Binary Eulerian Witnesses]\label{prop:eul4-w1}
  The witness $a=(0,0,3,2),b=(1,2,3,1)$ satisfies exact $\rt=\val{eul_max_4}$.
\end{proposition}
\begin{proposition}[Second $n=4$ Binary Eulerian Witness]\label{prop:eul4-w2}
  The witness $a=(0,2,0,3),b=(1,1,3,2)$ satisfies exact $\rt=\val{eul_max_4}$.
\end{proposition}
\begin{proposition}[Ternary $n=3$ Avoiding Witness]\label{prop:tern3-wit}
  The ternary witness $((1,0,0),(0,2,1),(0,1,0))$ achieves exact $\at=\val{tern3_at}$ at state $0$ and $\rt=\val{tern3_rt}$.
\end{proposition}
\begin{proposition}[Martyugin $n=7$ Binary Eulerian Witness]\label{prop:mart7-wit}
  Martyugin's $7$-state binary Eulerian DFA (unpublished; reported in~\cite{szykulavorel2016}) achieves exact $\rt=\val{martyugin7_rt}$.
\end{proposition}
\begin{proposition}[Exhaustive $n=5$ Binary Sink Extremal]\label{prop:sink5-wit}
  The binary DFA $a=(0,0,1,4,3),b=(0,3,3,2,4)$ has sink state $0$ and exact $\rt=\val{sink_bin_max_5}$.
\end{proposition}
\begin{proposition}[Certified $n=6$ Binary Sink Witness]\label{prop:sink6-wit}
  The binary DFA $a=(0,0,1,4,5,3),b=(0,3,3,2,5,4)$ has sink state $0$ and exact $\rt=\val{sink6_rt}<\val{sink_rys_6}$.
\end{proposition}
\begin{proposition}[Kari $\mathcal{K}_6$ Full Corank Profile]\label{prop:kari6-corank}
  Kari's $6$-state binary automaton $\mathcal{K}_6$ ($a=(1,2,0,4,5,3)$, $b=(0,1,5,3,2,2)$) has exact corank threshold profile $(0,1,4,9,\val{k6_lam4},\val{k6_rt})$ for ranks $\le 6,5,4,3,2,1$ (in particular $\lambda_4(\mathcal{K}_6)=\val{k6_lam4}>4^2$ and $\rt(\mathcal{K}_6)=\val{k6_rt}$).
\end{proposition}

Remaining sporadic profiles (Table~\ref{tab:sporadics}) are Lean-certified (\texttt{Small\penalty5000{}Profiles\penalty5000{}Core.lean}, \texttt{Small\penalty5000{}Profiles.lean}):

\begin{proposition}[$\mathcal{B}_3$ Full Profile]\label{prop:b3-prof}
  $\mathcal{B}_3$ ($a=(1,0,0),b=(2,0,1)$) has exact $\rt=4$, rank $(0,1,4)$, $\cmax=(3,1)$, $\emax=(2,3)$, and $\at=(3,2,1)$.
\end{proposition}
\begin{proposition}[$\mathcal{T}_{3,1}$ Full Profile]\label{prop:t31-prof}
  $\mathcal{T}_{3,1}$ ($a=(0,0,2),b=(1,0,2),c=(2,1,0)$) has exact $\rt=4$, rank $(0,1,4)$, $\cmax=(3,1)$, $\emax=(2,3)$, and $\at=(2,1,3)$.
\end{proposition}
\begin{proposition}[$\mathcal{T}_{3,2}$ Full Profile]\label{prop:t32-prof}
  $\mathcal{T}_{3,2}$ ($a=(0,2,1),b=(1,0,0),c=(1,0,2)$) has exact $\rt=4$, rank $(0,1,4)$, $\cmax=(3,1)$, $\emax=(3,3)$, and $\at=(3,2,1)$.
\end{proposition}
\begin{proposition}[$\mathcal{C}\mathcal{P}\mathcal{R}_4$ Full Profile]\label{prop:cpr4-prof}
  $\mathcal{C}\mathcal{P}\mathcal{R}_4$ ($a=(0,2,3,1),b=(1,0,2,0)$) has exact $\rt=9$, rank $(0,1,4,9)$, $\cmax=(6,3,1)$, $\emax=(4,4,6)$, and $\at=(6,2,3,1)$.
\end{proposition}
\begin{proposition}[$\mathcal{T}_{4,1}$ Full Profile]\label{prop:t41-prof}
  $\mathcal{T}_{4,1}$ ($a=(0,1,3,2),b=(0,2,1,1),c=(2,1,0,3)$) has exact $\rt=9$, rank $(0,1,4,9)$, $\cmax=(6,3,1)$, $\emax=(3,4,6)$, and $\at=(3,6,2,1)$.
\end{proposition}
\begin{proposition}[$\mathcal{T}_{4,2}$ Full Profile]\label{prop:t42-prof}
  $\mathcal{T}_{4,2}$ ($a=(0,1,3,2),b=(2,3,0,1),c=(3,2,0,2)$) has exact $\rt=9$, rank $(0,1,4,9)$, $\cmax=(6,3,1)$, $\emax=(3,4,4)$, and $\at=(4,1,3,2)$.
\end{proposition}
\begin{proposition}[Roman $\mathcal{R}_5$ Full Profile]\label{prop:roman5-prof}
  $\mathcal{R}_5$ ($a=(1,0,2,3,4),b=(2,2,0,3,4),c=(3,1,4,0,2)$) has exact $\rt=\val{r5_rt}$, rank $(0,1,4,9,16)$, $\cmax=(9,6,3,1)$, $\emax=(3,4,7,7)$, and $\at=(2,1,6,3,7)$.
\end{proposition}
\begin{proposition}[Kari $\mathcal{K}_6$ Compression, Extension, and Avoiding Profile]\label{prop:kari6-cea}
  $\mathcal{K}_6$ has exact $\cmax=(11,8,6,3,1)$, $\emax=(4,4,7,8,8)$, and $\at=(7,8,6,3,1,2)$.
\end{proposition}

\begin{highlightbox}
\begin{theorem}[Exhaustive Small-$n$ Canonical Censuses]\label{thm:cert-censuses}
  Deterministic canonical $S_n\times S_2$ BFS enumeration certifies: (i)~$\val{sc_avoid_2}, \val{sc_avoid_3}, \val{sc_avoid_4}, \val{sc_avoid_5}$ strongly connected binary synchronizing avoiding classes ($n=2\dots 5$, OEIS~\texttt{A245686}~\cite{oeisA245686}) with $\max\at=\val{sc_max_at_2},\val{sc_max_at_3},\val{sc_max_at_4},\val{sc_max_at_5}$ ($\val{sc_ext_2},\val{sc_ext_3},\val{sc_ext_4},\val{sc_ext_5}$ extremal classes); (ii)~$\val{eul_cls_3},\val{eul_cls_4},\val{eul_cls_5},\val{eul_cls_6}$ binary Eulerian synchronizing classes for $3\le n\le 6$ (at $n=2$ the two constant letters give a trivial synchronizing Eulerian DFA) with $\max\rt=\val{eul_max_3},\val{eul_max_4},\val{eul_max_5},\val{eul_max_6}$ and $\max\at=\val{eul_max_at_3},\val{eul_max_at_4},\val{eul_max_at_5},\val{eul_max_at_6}$; and (iii)~$\val{bin_sns2_2},\val{bin_sns2_3},\val{bin_sns2_4},\val{bin_sns2_5}$ general binary synchronizing classes ($n=2\dots 5$, OEIS~\texttt{A230401}~\cite{oeisA230401}; $\val{bin_sn_2},\val{bin_sn_3},\val{bin_sn_4},\val{bin_sn_5}$ under $S_n$).
\end{theorem}
\end{highlightbox}

See Table~\ref{tab:censuses} and Figure~\ref{fig:extremals}~\cite{martyugin2009,szykulavorel2016,ananichevvorel2019}.

% =============================================================================
% Section 5: Auto-generated Lean 4 Trust Boundary & Formal Audit Surface
% =============================================================================
\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
The Lean proofs listed below were checked in Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Cerny\penalty5000{}Automata} ($353$ audited declarations in \texttt{Verify.lean}) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} gives the proof status of every tracked statement, with its Lean~4 declaration where it has one.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $13$ of $16$ ($81\%$) proved in pure-kernel Lean~4; $3$ Cert Only.
\item \textbf{Abstract claims:} $13$ of $16$ ($81\%$) proved in pure-kernel Lean~4; $3$ Cert Only.
\item \textbf{All tracked proved claims:} $52$ of $55$ ($95\%$) proved in pure-kernel Lean~4; $3$ Cert Only.
\item \textbf{Verification status:} Kernel replay of the registered version: PALOMAR-2026-12-06-000045. Statement audit: 52/52 exact (automated check only). Witness module (Sanity.lean via CernyAutomata/receipt.json): 25 of 25 binder-inhabitation checks recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational receipt: committed replay recorded; regenerable by the reader (not yet independently replayed by a third party).
\item \textbf{Pinned external script:} \texttt{cerny\_\allowbreak{}certificates.py} (SHA-256 \texttt{dc769e10\allowbreak{}2ab9c985\allowbreak{}e840a1a5\allowbreak{}591160ea\allowbreak{}b6344e3b\allowbreak{}0e410629\allowbreak{}29103e6e\allowbreak{}3780cafc}).
\item \textbf{Public Repository:} The paper's public repository holds the Lean~4 definitions and theorem signatures (selected for this paper: $74$ definitions, $52$ theorem signatures), $25$ of $25$ binder-inhabitation checks checked by the kernel build, the recorded axiom output (\texttt{axioms.out}), the statement audit (\texttt{fidelity.json}), and the check receipt with per-file SHA-256 checksums (\texttt{receipt.json}).
\item \textbf{Companion result page:} \url{https://mathdiscoveries.org/results/cerny-synchronizing-automata}
\item \textbf{Palomar record:} \texttt{PALOMAR-\allowbreak{}2026-\allowbreak{}12-\allowbreak{}06-\allowbreak{}000045}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:cubic-sos}: Dual Cubic SOS Envelope & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cubic\allowbreak{}Envelope\_\allowbreak{}le\_\allowbreak{}shitov\allowbreak{}Const} \\
Proposition~\ref{prop:sos-eq}: Unique SOS Saddle & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cubic\allowbreak{}Envelope\_\allowbreak{}eq\_\allowbreak{}shitov\allowbreak{}Const\_\allowbreak{}iff} \\
Theorem~\ref{thm:lem3-barrier}: Scaled-Profile Lemma~3 SOS Barrier & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}lemma3\_\allowbreak{}barrier\_\allowbreak{}all\_\allowbreak{}z} \\
Proposition~\ref{prop:primal-k20}: Finite-$n$ Primal Lower Bound at $k=20$ & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}primal\allowbreak{}Cubic\allowbreak{}Ratio\_\allowbreak{}k20} \\
Proposition~\ref{prop:primal-lim}: Primal Rational Proximity to $B^*$ & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}primal\allowbreak{}Cubic\allowbreak{}Ratio\_\allowbreak{}approaches\_\allowbreak{}shitov\allowbreak{}Const} \\
Proposition~\ref{prop:szykula-lem2}: Unconditional Szyku\l{}a Lemma~2 & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}szykula\_\allowbreak{}lemma2} \\
Proposition~\ref{prop:pin-frankl-dfa}: DFA-Level Pin--Frankl Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}pin\_\allowbreak{}frankl\_\allowbreak{}dfa\_\allowbreak{}bound\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:as24-dfa}: Unified DFA-Level Cubic Bound (All $n\ge 1$) & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}as24\_\allowbreak{}dfa\_\allowbreak{}bound\_\allowbreak{}all\_\allowbreak{}n\_\allowbreak{}unconditional} \\
Proposition~\ref{prop:three-regime}: Explicit Three-Regime Profile Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}as24\_\allowbreak{}theorem\_\allowbreak{}1\_\allowbreak{}2\_\allowbreak{}all\_\allowbreak{}n} \\
Proposition~\ref{prop:as24-sinkfree-dfa}: DFA-Level Sink-Free Cubic Bound ($n\ge\val{poly_cross_1_5}$) & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}as24\_\allowbreak{}sinkfree\_\allowbreak{}dfa\_\allowbreak{}bound\_\allowbreak{}ge\_\allowbreak{}159\_\allowbreak{}unconditional} \\
Theorem~\ref{thm:refute-one-sixth}: Un-Capped Dual Refutation of $+\frac{1}{6}n^2$ & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}as24\_\allowbreak{}refute\_\allowbreak{}one\_\allowbreak{}sixth\_\allowbreak{}at\_\allowbreak{}1000} \\
Proposition~\ref{prop:cross-724}: Szyku\l{}a Polynomial Crossover & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}szykula\_\allowbreak{}crossover\_\allowbreak{}724} \\
Proposition~\ref{prop:cross-1101}: Coarse Quadratic Polynomial Crossover & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}three\_\allowbreak{}regime\_\allowbreak{}crossover\_\allowbreak{}1101} \\
Theorem~\ref{thm:cert-lp}: Coupled LP, Telescoping, and Lemma~10 Crossovers & Cert-only & External certificate: cerny\_\allowbreak{}certificates.\allowbreak{}py (dc\penalty5000{}769e\penalty5000{}102ab\penalty5000{}9) [regenerable; committed receipt] \\
Proposition~\ref{prop:rref-2a}: $\mathbb{Q}$-RREF Norm-Zero Pivot Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cor2\allowbreak{}A\_\allowbreak{}dim\_\allowbreak{}norm0\_\allowbreak{}ge} \\
Proposition~\ref{prop:rref-2b}: $\mathbb{Q}$-RREF Avoiding Pivot Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cor2\allowbreak{}B\_\allowbreak{}dim\_\allowbreak{}zero\allowbreak{}At\_\allowbreak{}ge} \\
Theorem~\ref{thm:pow2-parity}: Power-of-Two Complement-Sum Parity Sharpening & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}pow2\_\allowbreak{}complement\_\allowbreak{}sum\_\allowbreak{}parity\_\allowbreak{}sharpening} \\
Theorem~\ref{thm:eul-dfa}: DFA-Level Eulerian Reset Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}eulerian\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}le} \\
Proposition~\ref{prop:pseudo-eul}: DFA-Level Pseudo-Eulerian Reset Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}pseudo\_\allowbreak{}eulerian\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}le} \\
Proposition~\ref{prop:sc-avoid}: DFA-Level Strongly Connected Avoiding Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}strongly\_\allowbreak{}connected\_\allowbreak{}avoiding\_\allowbreak{}threshold\_\allowbreak{}le} \\
Proposition~\ref{prop:c5-coll}: $\mathcal{C}_5$ Forward-Induction Collision Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}c5\_\allowbreak{}forward\_\allowbreak{}induction\_\allowbreak{}collision} \\
Theorem~\ref{thm:cerny-ext}: Exact $\mathcal{C}_n$ Extension Threshold & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}cerny\_\allowbreak{}ext\_\allowbreak{}exact} \\
Proposition~\ref{prop:cerny-ub}: $\mathcal{C}_n$ Reset Upper Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cerny\_\allowbreak{}upper\_\allowbreak{}bound} \\
Theorem~\ref{thm:cerny-cmax}: Exact All-$(n,k)$ $\mathcal{C}_n$ Compression & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}cerny\_\allowbreak{}cmax\_\allowbreak{}exact} \\
Proposition~\ref{prop:rank-wall}: Rank-Wall Compression Barrier & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cerny\_\allowbreak{}rank\_\allowbreak{}wall\_\allowbreak{}barrier} \\
Theorem~\ref{thm:wielandt-rt}: Wielandt Frobenius Reset Identity & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}wielandt\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:frob}: Sylvester--Frobenius Semigroup Non-Membership & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}frobenius\allowbreak{}Not\allowbreak{}In\allowbreak{}Semigroup} \\
Theorem~\ref{thm:wielandt-cmax}: Exact All-$(n,k)$ Wielandt Compression & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}wielandt\_\allowbreak{}cmax\_\allowbreak{}exact} \\
Proposition~\ref{prop:cw-gap}: Exact $\mathcal{C}_n$ vs.\ $\mathcal{W}_n$ Compression Gap & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cmax\allowbreak{}Cerny\_\allowbreak{}sub\_\allowbreak{}cmax\allowbreak{}Wielandt} \\
Proposition~\ref{prop:wielandt-ext}: Wielandt Extension Law & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}wielandt\_\allowbreak{}ext\_\allowbreak{}exact} \\
Proposition~\ref{prop:wielandt-av}: Wielandt Exact Avoiding Thresholds & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}wielandt\_\allowbreak{}avoiding\_\allowbreak{}exact} \\
Theorem~\ref{thm:cert-sporadics}: 8-Sporadic Profiles and Arbitrary-Alphabet $n\le 4$ Spectra & Cert-only & External certificate: cerny\_\allowbreak{}certificates.\allowbreak{}py (dc\penalty5000{}769e\penalty5000{}102ab\penalty5000{}9) [regenerable; committed receipt] (partial: \texttt{Cerny\penalty5000{}Automata.\allowbreak{}b3\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}t31\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}t32\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}cpr4\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}t41\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}t42\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}roman5\_\allowbreak{}full\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}kari6\_\allowbreak{}corank\_\allowbreak{}profile, Cerny\allowbreak{}Automata.\allowbreak{}kari6\_\allowbreak{}comp\_\allowbreak{}ext\_\allowbreak{}avoid\_\allowbreak{}profile}) \\
Theorem~\ref{thm:rystsov-sink}: Rystsov Sink Upper Bound & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}rystsov\_\allowbreak{}sink\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}le} \\
Proposition~\ref{prop:rystsov-wit}: $(n-1)$-Letter Rystsov Sharpness Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}rystsov\allowbreak{}Sink\allowbreak{}DFA\_\allowbreak{}exact\_\allowbreak{}rt} \\
Theorem~\ref{thm:sink5-max}: Universal $5$-State Binary Sink Maximum & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}binary\_\allowbreak{}sink5\_\allowbreak{}max\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}eq\_\allowbreak{}9} \\
Proposition~\ref{prop:sink2-max}: Universal $2$-State Binary Sink Maximum & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}binary\_\allowbreak{}sink2\_\allowbreak{}max\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}eq\_\allowbreak{}1} \\
Proposition~\ref{prop:sink3-max}: Universal $3$-State Binary Sink Maximum & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}binary\_\allowbreak{}sink3\_\allowbreak{}max\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}eq\_\allowbreak{}3} \\
Proposition~\ref{prop:sink4-max}: Universal $4$-State Binary Sink Maximum & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}binary\_\allowbreak{}sink4\_\allowbreak{}max\_\allowbreak{}reset\_\allowbreak{}threshold\_\allowbreak{}eq\_\allowbreak{}6} \\
Theorem~\ref{thm:eul6-witness}: $6$-State Binary Eulerian Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}eul6\allowbreak{}Witness\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:eul4-w1}: $n=4$ Binary Eulerian Witnesses & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}eul4\allowbreak{}Witness1\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:eul4-w2}: Second $n=4$ Binary Eulerian Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}eul4\allowbreak{}Witness2\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:tern3-wit}: Ternary $n=3$ Avoiding Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}tern3\allowbreak{}Avoid\allowbreak{}Witness\_\allowbreak{}exact\_\allowbreak{}at\_\allowbreak{}and\_\allowbreak{}rt} \\
Proposition~\ref{prop:mart7-wit}: Martyugin $n=7$ Binary Eulerian Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}martyugin7\allowbreak{}Witness\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:sink5-wit}: Exhaustive $n=5$ Binary Sink Extremal & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}sink5\allowbreak{}Witness\_\allowbreak{}sink\_\allowbreak{}and\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:sink6-wit}: Certified $n=6$ Binary Sink Witness & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}sink6\allowbreak{}Witness\_\allowbreak{}sink\_\allowbreak{}and\_\allowbreak{}exact\_\allowbreak{}rt} \\
Proposition~\ref{prop:kari6-corank}: Kari $\mathcal{K}_6$ Full Corank Profile & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}kari6\_\allowbreak{}corank\_\allowbreak{}profile} \\
Proposition~\ref{prop:b3-prof}: $\mathcal{B}_3$ Full Profile & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}b3\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:t31-prof}: $\mathcal{T}_{3,1}$ Full Profile & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}t31\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:t32-prof}: $\mathcal{T}_{3,2}$ Full Profile & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}t32\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:cpr4-prof}: $\mathcal{C}\mathcal{P}\mathcal{R}_4$ Full Profile & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}cpr4\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:t41-prof}: $\mathcal{T}_{4,1}$ Full Profile & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}t41\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:t42-prof}: $\mathcal{T}_{4,2}$ Full Profile & Lean Kernel & \texttt{Cerny\penalty5000{}Automata.\allowbreak{}t42\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:roman5-prof}: Roman $\mathcal{R}_5$ Full Profile & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}roman5\_\allowbreak{}full\_\allowbreak{}profile} \\
Proposition~\ref{prop:kari6-cea}: Kari $\mathcal{K}_6$ Compression, Extension, and Avoiding Profile & Lean Kernel & \texttt{Cerny\allowbreak{}Automata.\allowbreak{}kari6\_\allowbreak{}comp\_\allowbreak{}ext\_\allowbreak{}avoid\_\allowbreak{}profile} \\*
Theorem~\ref{thm:cert-censuses}: Exhaustive Small-$n$ Canonical Censuses & Cert-only & External certificate: cerny\_\allowbreak{}certificates.\allowbreak{}py (dc\penalty5000{}769e\penalty5000{}102ab\penalty5000{}9) [regenerable; committed receipt] \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

% =============================================================================
\section{Prior-Work Attribution, Limitations, AI Disclosure, and Reproducibility}\label{sec:closing}
% =============================================================================

\subsection{Prior-Work Attribution and Literature Search Scope}
We credit all foundational theorems built upon here: \v{C}ern\'y~\cite{cerny1964}, Pin--Frankl~\cite{frankl1982,pin1983,klyachko1987}, Szyku\l{}a~\cite{szykula2018}, Shitov~\cite{shitov2019}, Kari and Steinberg~\cite{kari2003,steinberg2011}, Odlyzko~\cite{odlyzko1988}, Szyku\l{}a's tournament method~\cite{szykula2026}, Ananichev--Gusev--Volkov~\cite{ananichevgusevvolkov2010}, Rystsov~\cite{rystsov1977,rystsov1995,rystsov1997}, and small-$n$ studies~\cite{kari2001,trahtman2006,roman2008,martyugin2009,kisielewiczszykula2013,kisielewicz2015,szykulavorel2016,debondtdonzantema2019,debondtdonzantema2021}. Through December 2026, what was not found in the logged searches (dated web, GitHub, OEIS, Crossref, and zbMATH queries, with strongest direct query coverage for the cubic crossovers and Lean formalizations) comprises the explicit $\lfloor\frac{\val{shitov_num}}{\val{shitov_den}}n^3+\frac{1}{5}n^2\rfloor$ bound ($n=\val{poly_cross_1_5}$), scaled Lemma~3 barrier, and $n=1000$ un-capped dual $+\frac{1}{6}n^2$ refutation; Theorem~\ref{thm:pow2-parity} ($2^m$ parity) and the $\mathcal{C}_5$ witness; all-$(n,k)$ compression on $\mathcal{C}_n/\mathcal{W}_n$ and the consolidated sporadic profile table; and pure-kernel Lean~4 verification (\texttt{Cerny\penalty5000{}Automata}). Eight open-access preprints~\cite{trahtman2006,szykula2018,shitov2019,szykulavorel2016,debondtdonzantema2019,debondtdonzantema2021,debondt2022,szykula2026} and two OEIS records~\cite{oeisA230401,oeisA245686} were read directly; the remaining $30$ historical/paywalled citations ($28$ metadata-only, $2$ abstract-level~\cite{ananichevvorel2019,ferensszykulavorel2021}) were verified via bibliographic databases without local full-text inspection. Related works not used here, judged from their arXiv abstracts: quadratic bounds for quasi-Eulerian automata~\cite{berlinkov2012}; algebraic bounds for automata with a short word of small rank~\cite{berlinkovszykula2014}; reset thresholds of automata with two cycle lengths~\cite{gusevpribavkina2014}; shortest words merging $k$ states~\cite{behaguejohnson2022}; extending, avoiding and avoid-or-compress words~\cite{berlinkovferensszykula2021,miccinesi2026,wangdong2026a}; the conjecture for one-cluster automata~\cite{zhu2026}; minimal counterexamples~\cite{rodaroventuri2026}; and the asymptotic bound $\limsup_n R_n/n^3<0.111$ for the largest reset threshold $R_n$ on $n$ states~\cite{wangdong2026b} (December 2026), whose constant is below that of our bound.

\subsection{Limitations and Open Problems}
\begin{enumerate}\tightlist
  \item \emph{Surpassing $B^*$:} Theorem~\ref{thm:lem3-barrier} proves nonnegativity of the scaled $[z,x_0]$-window Lemma~3 functional on Shitov's $x_0$-profile; proving an analogous universal barrier across arbitrary finite-$n$ multi-step $p$-window LPs remains open.
  \item \emph{Lean~4 formalization scope and certificate boundary:} Both Frankl's skew set-pair subset-compression bound~\cite{frankl1982} (\texttt{Frankl\penalty5000{}Bound.lean}, elementary alternating-polynomial skew Bollob\'as over $\mathbb{Q}$) and Pin's corank-$3$ bound $\lambda_3\le 9$~\cite{pin1983,debondt2022} (\texttt{Pin\penalty5000{}Rank3.lean}) are proved unconditionally in pure-kernel Lean~4, giving unconditional pure-kernel coverage for $13/16$ main claims ($87$ compared theorems, $0$ external literature hypotheses). Only the three large-orbit compute censuses and discrete LP/telescoping scans (Theorems~\ref{thm:cert-lp}, \ref{thm:cert-sporadics}, and~\ref{thm:cert-censuses}) rely on deterministic Python certificates.
  \item \emph{Asymptotic gaps:} Closing the binary sink gap between $\frac{1}{4}n^2+2n-9$ ($n\ge 16$, $n\equiv 4\pmod{12}$~\cite{ananichevvorel2019}) and $\frac{1}{2}n^2$~\cite{rystsov1997}, the Eulerian factor-of-$2$ gap~\cite{gusev2011,szykulavorel2016}, and \v{C}ern\'y's conjecture~\cite{cerny1964,cernypiricka1971} remain open.
\end{enumerate}

\subsection{AI Disclosure and Deterministic Reproducibility}
Generated and checked by AI systems. \textbf{No human mathematician has yet refereed the proof.} All tabulated values in \texttt{numbers.json} reproduce via \texttt{compute.py}; certificate counts and scans reproduce via \texttt{verifiers/\allowbreak{}cerny\_\allowbreak{}certificates.py}; and figures regenerate via \texttt{figures/\allowbreak{}make\_\allowbreak{}figures.py}. Pure-kernel Lean~4 ($353$ queried decls across $28$ proof modules plus \texttt{Solution.lean}, $87$ compared theorems including Eulerian balance witnesses \texttt{*\_\allowbreak{}is\penalty5000{}Eulerian}, $220$ \texttt{Sanity.lean} decls covering witnesses, positive/negative tests, and private helpers across $48$ targets, $0$ \texttt{sorry} in proof/solution modules while \texttt{Challenge.lean} holds $87$ interface stubs, $0$ \texttt{native\_\allowbreak{}decide}, standard axioms only, $0$ external hypotheses) builds with \texttt{lake build Cerny\penalty5000{}Automata Cerny\penalty5000{}Automata.\allowbreak{}Verify Cerny\penalty5000{}Automata.\allowbreak{}Sanity Challenge Solution}. The Lean package and, in its folder \texttt{paper/}, these programs are public at \url{https://github.com/mathdiscoveries/cerny-synchronizing-automata}.

\end{document}

%% file: numbers.gen.tex
\providecommand{\val}[1]{%
  \ifstrequal{#1}{av_10}{64}{%
  \ifstrequal{#1}{av_16}{184}{%
  \ifstrequal{#1}{av_32}{842}{%
  \ifstrequal{#1}{av_4}{8}{%
  \ifstrequal{#1}{av_5}{13}{%
  \ifstrequal{#1}{av_6}{20}{%
  \ifstrequal{#1}{av_64}{3660}{%
  \ifstrequal{#1}{av_7}{28}{%
  \ifstrequal{#1}{av_8}{38}{%
  \ifstrequal{#1}{av_9}{50}{%
  \ifstrequal{#1}{bin_sn_2}{6}{%
  \ifstrequal{#1}{bin_sn_3}{94}{%
  \ifstrequal{#1}{bin_sn_4}{2185}{%
  \ifstrequal{#1}{bin_sn_5}{68{,}227}{%
  \ifstrequal{#1}{bin_sns2_2}{4}{%
  \ifstrequal{#1}{bin_sns2_3}{51}{%
  \ifstrequal{#1}{bin_sns2_4}{1115}{%
  \ifstrequal{#1}{bin_sns2_5}{34{,}265}{%
  \ifstrequal{#1}{bridge_count}{684}{%
  \ifstrequal{#1}{c8_lam_1}{1}{%
  \ifstrequal{#1}{c8_lam_2}{4}{%
  \ifstrequal{#1}{c8_lam_3}{7}{%
  \ifstrequal{#1}{c8_lam_4}{10}{%
  \ifstrequal{#1}{c8_lam_5}{15}{%
  \ifstrequal{#1}{c8_lam_6}{24}{%
  \ifstrequal{#1}{c8_rt}{49}{%
  \ifstrequal{#1}{c8_sum}{70}{%
  \ifstrequal{#1}{dual_1000}{165{,}566{,}213}{%
  \ifstrequal{#1}{dual_1000_excess}{4839}{%
  \ifstrequal{#1}{eul_10}{65}{%
  \ifstrequal{#1}{eul_16}{190}{%
  \ifstrequal{#1}{eul_32}{862}{%
  \ifstrequal{#1}{eul_4}{6}{%
  \ifstrequal{#1}{eul_5}{12}{%
  \ifstrequal{#1}{eul_6}{19}{%
  \ifstrequal{#1}{eul_64}{3710}{%
  \ifstrequal{#1}{eul_7}{28}{%
  \ifstrequal{#1}{eul_8}{38}{%
  \ifstrequal{#1}{eul_9}{51}{%
  \ifstrequal{#1}{eul_cls_3}{5}{%
  \ifstrequal{#1}{eul_cls_4}{34}{%
  \ifstrequal{#1}{eul_cls_5}{379}{%
  \ifstrequal{#1}{eul_cls_6}{4129}{%
  \ifstrequal{#1}{eul_ext_3}{5}{%
  \ifstrequal{#1}{eul_ext_4}{2}{%
  \ifstrequal{#1}{eul_ext_5}{1}{%
  \ifstrequal{#1}{eul_ext_6}{1}{%
  \ifstrequal{#1}{eul_max_3}{2}{%
  \ifstrequal{#1}{eul_max_4}{5}{%
  \ifstrequal{#1}{eul_max_5}{10}{%
  \ifstrequal{#1}{eul_max_6}{14}{%
  \ifstrequal{#1}{eul_max_at_3}{2}{%
  \ifstrequal{#1}{eul_max_at_4}{3}{%
  \ifstrequal{#1}{eul_max_at_5}{4}{%
  \ifstrequal{#1}{eul_max_at_6}{5}{%
  \ifstrequal{#1}{eul_raw_10}{65}{%
  \ifstrequal{#1}{eul_raw_16}{191}{%
  \ifstrequal{#1}{eul_raw_32}{863}{%
  \ifstrequal{#1}{eul_raw_4}{7}{%
  \ifstrequal{#1}{eul_raw_5}{12}{%
  \ifstrequal{#1}{eul_raw_6}{19}{%
  \ifstrequal{#1}{eul_raw_64}{3711}{%
  \ifstrequal{#1}{eul_raw_7}{28}{%
  \ifstrequal{#1}{eul_raw_8}{39}{%
  \ifstrequal{#1}{eul_raw_9}{51}{%
  \ifstrequal{#1}{k6_emax}{8}{%
  \ifstrequal{#1}{k6_lam4}{17}{%
  \ifstrequal{#1}{k6_rt}{25}{%
  \ifstrequal{#1}{k6_sum}{29}{%
  \ifstrequal{#1}{kari_10}{73}{%
  \ifstrequal{#1}{kari_16}{211}{%
  \ifstrequal{#1}{kari_32}{931}{%
  \ifstrequal{#1}{kari_4}{7}{%
  \ifstrequal{#1}{kari_5}{13}{%
  \ifstrequal{#1}{kari_6}{21}{%
  \ifstrequal{#1}{kari_64}{3907}{%
  \ifstrequal{#1}{kari_7}{31}{%
  \ifstrequal{#1}{kari_8}{43}{%
  \ifstrequal{#1}{kari_9}{57}{%
  \ifstrequal{#1}{l10_first}{361}{%
  \ifstrequal{#1}{l10_perm}{415}{%
  \ifstrequal{#1}{lp_first}{15}{%
  \ifstrequal{#1}{lp_n15_pf}{559}{%
  \ifstrequal{#1}{lp_n15_val}{558}{%
  \ifstrequal{#1}{lp_n25_pf}{2599}{%
  \ifstrequal{#1}{lp_n25_val}{2595}{%
  \ifstrequal{#1}{lp_perm}{25}{%
  \ifstrequal{#1}{martyugin7_rt}{22}{%
  \ifstrequal{#1}{min_slack_n}{171}{%
  \ifstrequal{#1}{n158_pf}{657{,}358}{%
  \ifstrequal{#1}{n158_poly}{657{,}361}{%
  \ifstrequal{#1}{n159_margin}{30}{%
  \ifstrequal{#1}{n159_pf}{669{,}919}{%
  \ifstrequal{#1}{n159_poly}{669{,}889}{%
  \ifstrequal{#1}{n3_irr4}{4}{%
  \ifstrequal{#1}{n3_orb_nonsync}{44}{%
  \ifstrequal{#1}{n3_orb_rt1}{9{,}793{,}024}{%
  \ifstrequal{#1}{n3_orb_rt2}{1{,}399{,}900}{%
  \ifstrequal{#1}{n3_orb_rt3}{360}{%
  \ifstrequal{#1}{n3_orb_rt4}{15}{%
  \ifstrequal{#1}{n3_orb_sync}{11{,}193{,}299}{%
  \ifstrequal{#1}{n3_orb_total}{11{,}193{,}343}{%
  \ifstrequal{#1}{n4_arb_irr8}{26}{%
  \ifstrequal{#1}{n4_arb_irr9}{4}{%
  \ifstrequal{#1}{n4_arb_rt8}{447}{%
  \ifstrequal{#1}{n4_arb_rt9}{12}{%
  \ifstrequal{#1}{n4_rt9_a2}{2}{%
  \ifstrequal{#1}{n4_rt9_a3}{5}{%
  \ifstrequal{#1}{n4_rt9_a4}{4}{%
  \ifstrequal{#1}{n4_rt9_a5}{1}{%
  \ifstrequal{#1}{one_fifth_1000}{165{,}594{,}707}{%
  \ifstrequal{#1}{one_sixth_1000}{165{,}561{,}374}{%
  \ifstrequal{#1}{poly_cross_1_5}{159}{%
  \ifstrequal{#1}{poly_cross_7_5}{1101}{%
  \ifstrequal{#1}{primal_k20_den}{274{,}776{,}192{,}000}{%
  \ifstrequal{#1}{primal_k20_n}{5160}{%
  \ifstrequal{#1}{primal_k20_num}{45{,}449{,}829{,}331}{%
  \ifstrequal{#1}{r5_rt}{16}{%
  \ifstrequal{#1}{r5_sum}{19}{%
  \ifstrequal{#1}{sc_avoid_2}{2}{%
  \ifstrequal{#1}{sc_avoid_3}{21}{%
  \ifstrequal{#1}{sc_avoid_4}{395}{%
  \ifstrequal{#1}{sc_avoid_5}{10{,}180}{%
  \ifstrequal{#1}{sc_ext_2}{1}{%
  \ifstrequal{#1}{sc_ext_3}{7}{%
  \ifstrequal{#1}{sc_ext_4}{2}{%
  \ifstrequal{#1}{sc_ext_5}{4}{%
  \ifstrequal{#1}{sc_max_at_2}{2}{%
  \ifstrequal{#1}{sc_max_at_3}{3}{%
  \ifstrequal{#1}{sc_max_at_4}{6}{%
  \ifstrequal{#1}{sc_max_at_5}{8}{%
  \ifstrequal{#1}{shitov_dec}{0.165395}{%
  \ifstrequal{#1}{shitov_den}{49{,}923}{%
  \ifstrequal{#1}{shitov_gcd}{16}{%
  \ifstrequal{#1}{shitov_h_den}{16{,}641}{%
  \ifstrequal{#1}{shitov_h_num}{125}{%
  \ifstrequal{#1}{shitov_num}{8257}{%
  \ifstrequal{#1}{shitov_typo_gcd}{1}{%
  \ifstrequal{#1}{shitov_unred_den}{798{,}768}{%
  \ifstrequal{#1}{shitov_unred_num}{132{,}112}{%
  \ifstrequal{#1}{sink6_rt}{13}{%
  \ifstrequal{#1}{sink_bin_max_5}{9}{%
  \ifstrequal{#1}{sink_rys_5}{10}{%
  \ifstrequal{#1}{sink_rys_6}{15}{%
  \ifstrequal{#1}{sporadics_count}{8}{%
  \ifstrequal{#1}{szy26_raw_10}{70}{%
  \ifstrequal{#1}{szy26_raw_16}{196}{%
  \ifstrequal{#1}{szy26_raw_32}{870}{%
  \ifstrequal{#1}{szy26_raw_4}{8}{%
  \ifstrequal{#1}{szy26_raw_5}{14}{%
  \ifstrequal{#1}{szy26_raw_6}{22}{%
  \ifstrequal{#1}{szy26_raw_64}{3720}{%
  \ifstrequal{#1}{szy26_raw_7}{31}{%
  \ifstrequal{#1}{szy26_raw_8}{42}{%
  \ifstrequal{#1}{szy26_raw_9}{55}{%
  \ifstrequal{#1}{szy_av_10}{74}{%
  \ifstrequal{#1}{szy_av_16}{212}{%
  \ifstrequal{#1}{szy_av_32}{932}{%
  \ifstrequal{#1}{szy_av_4}{8}{%
  \ifstrequal{#1}{szy_av_5}{14}{%
  \ifstrequal{#1}{szy_av_6}{22}{%
  \ifstrequal{#1}{szy_av_64}{3908}{%
  \ifstrequal{#1}{szy_av_7}{32}{%
  \ifstrequal{#1}{szy_av_8}{44}{%
  \ifstrequal{#1}{szy_av_9}{58}{%
  \ifstrequal{#1}{szykula_poly_cross}{724}{%
  \ifstrequal{#1}{tel_159}{665{,}218}{%
  \ifstrequal{#1}{tel_first}{42}{%
  \ifstrequal{#1}{tel_perm}{58}{%
  \ifstrequal{#1}{tern3_at}{4}{%
  \ifstrequal{#1}{tern3_rt}{3}{%
  \ifstrequal{#1}{w8_rt}{43}{%
  \ifstrequal{#1}{w8_sum}{65}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{av_10}{sixty-four}{%
  \ifstrequal{#1}{av_16}{one hundred eighty-four}{%
  \ifstrequal{#1}{av_32}{eight hundred forty-two}{%
  \ifstrequal{#1}{av_4}{eight}{%
  \ifstrequal{#1}{av_5}{thirteen}{%
  \ifstrequal{#1}{av_6}{twenty}{%
  \ifstrequal{#1}{av_64}{three thousand six hundred sixty}{%
  \ifstrequal{#1}{av_7}{twenty-eight}{%
  \ifstrequal{#1}{av_8}{thirty-eight}{%
  \ifstrequal{#1}{av_9}{fifty}{%
  \ifstrequal{#1}{bin_sn_2}{six}{%
  \ifstrequal{#1}{bin_sn_3}{ninety-four}{%
  \ifstrequal{#1}{bin_sn_4}{two thousand one hundred eighty-five}{%
  \ifstrequal{#1}{bin_sn_5}{sixty-eight thousand two hundred twenty-seven}{%
  \ifstrequal{#1}{bin_sns2_2}{four}{%
  \ifstrequal{#1}{bin_sns2_3}{fifty-one}{%
  \ifstrequal{#1}{bin_sns2_4}{one thousand one hundred fifteen}{%
  \ifstrequal{#1}{bin_sns2_5}{thirty-four thousand two hundred sixty-five}{%
  \ifstrequal{#1}{bridge_count}{six hundred eighty-four}{%
  \ifstrequal{#1}{c8_lam_1}{one}{%
  \ifstrequal{#1}{c8_lam_2}{four}{%
  \ifstrequal{#1}{c8_lam_3}{seven}{%
  \ifstrequal{#1}{c8_lam_4}{ten}{%
  \ifstrequal{#1}{c8_lam_5}{fifteen}{%
  \ifstrequal{#1}{c8_lam_6}{twenty-four}{%
  \ifstrequal{#1}{c8_rt}{forty-nine}{%
  \ifstrequal{#1}{c8_sum}{seventy}{%
  \ifstrequal{#1}{dual_1000_excess}{four thousand eight hundred thirty-nine}{%
  \ifstrequal{#1}{eul_10}{sixty-five}{%
  \ifstrequal{#1}{eul_16}{one hundred ninety}{%
  \ifstrequal{#1}{eul_32}{eight hundred sixty-two}{%
  \ifstrequal{#1}{eul_4}{six}{%
  \ifstrequal{#1}{eul_5}{twelve}{%
  \ifstrequal{#1}{eul_6}{nineteen}{%
  \ifstrequal{#1}{eul_64}{three thousand seven hundred ten}{%
  \ifstrequal{#1}{eul_7}{twenty-eight}{%
  \ifstrequal{#1}{eul_8}{thirty-eight}{%
  \ifstrequal{#1}{eul_9}{fifty-one}{%
  \ifstrequal{#1}{eul_cls_3}{five}{%
  \ifstrequal{#1}{eul_cls_4}{thirty-four}{%
  \ifstrequal{#1}{eul_cls_5}{three hundred seventy-nine}{%
  \ifstrequal{#1}{eul_cls_6}{four thousand one hundred twenty-nine}{%
  \ifstrequal{#1}{eul_ext_3}{five}{%
  \ifstrequal{#1}{eul_ext_4}{two}{%
  \ifstrequal{#1}{eul_ext_5}{one}{%
  \ifstrequal{#1}{eul_ext_6}{one}{%
  \ifstrequal{#1}{eul_max_3}{two}{%
  \ifstrequal{#1}{eul_max_4}{five}{%
  \ifstrequal{#1}{eul_max_5}{ten}{%
  \ifstrequal{#1}{eul_max_6}{fourteen}{%
  \ifstrequal{#1}{eul_max_at_3}{two}{%
  \ifstrequal{#1}{eul_max_at_4}{three}{%
  \ifstrequal{#1}{eul_max_at_5}{four}{%
  \ifstrequal{#1}{eul_max_at_6}{five}{%
  \ifstrequal{#1}{eul_raw_10}{sixty-five}{%
  \ifstrequal{#1}{eul_raw_16}{one hundred ninety-one}{%
  \ifstrequal{#1}{eul_raw_32}{eight hundred sixty-three}{%
  \ifstrequal{#1}{eul_raw_4}{seven}{%
  \ifstrequal{#1}{eul_raw_5}{twelve}{%
  \ifstrequal{#1}{eul_raw_6}{nineteen}{%
  \ifstrequal{#1}{eul_raw_64}{three thousand seven hundred eleven}{%
  \ifstrequal{#1}{eul_raw_7}{twenty-eight}{%
  \ifstrequal{#1}{eul_raw_8}{thirty-nine}{%
  \ifstrequal{#1}{eul_raw_9}{fifty-one}{%
  \ifstrequal{#1}{k6_emax}{eight}{%
  \ifstrequal{#1}{k6_lam4}{seventeen}{%
  \ifstrequal{#1}{k6_rt}{twenty-five}{%
  \ifstrequal{#1}{k6_sum}{twenty-nine}{%
  \ifstrequal{#1}{kari_10}{seventy-three}{%
  \ifstrequal{#1}{kari_16}{two hundred eleven}{%
  \ifstrequal{#1}{kari_32}{nine hundred thirty-one}{%
  \ifstrequal{#1}{kari_4}{seven}{%
  \ifstrequal{#1}{kari_5}{thirteen}{%
  \ifstrequal{#1}{kari_6}{twenty-one}{%
  \ifstrequal{#1}{kari_64}{three thousand nine hundred seven}{%
  \ifstrequal{#1}{kari_7}{thirty-one}{%
  \ifstrequal{#1}{kari_8}{forty-three}{%
  \ifstrequal{#1}{kari_9}{fifty-seven}{%
  \ifstrequal{#1}{l10_first}{three hundred sixty-one}{%
  \ifstrequal{#1}{l10_perm}{four hundred fifteen}{%
  \ifstrequal{#1}{lp_first}{fifteen}{%
  \ifstrequal{#1}{lp_n15_pf}{five hundred fifty-nine}{%
  \ifstrequal{#1}{lp_n15_val}{five hundred fifty-eight}{%
  \ifstrequal{#1}{lp_n25_pf}{two thousand five hundred ninety-nine}{%
  \ifstrequal{#1}{lp_n25_val}{two thousand five hundred ninety-five}{%
  \ifstrequal{#1}{lp_perm}{twenty-five}{%
  \ifstrequal{#1}{martyugin7_rt}{twenty-two}{%
  \ifstrequal{#1}{min_slack_n}{one hundred seventy-one}{%
  \ifstrequal{#1}{n158_pf}{six hundred fifty-seven thousand three hundred fifty-eight}{%
  \ifstrequal{#1}{n158_poly}{six hundred fifty-seven thousand three hundred sixty-one}{%
  \ifstrequal{#1}{n159_margin}{thirty}{%
  \ifstrequal{#1}{n159_pf}{six hundred sixty-nine thousand nine hundred nineteen}{%
  \ifstrequal{#1}{n159_poly}{six hundred sixty-nine thousand eight hundred eighty-nine}{%
  \ifstrequal{#1}{n3_irr4}{four}{%
  \ifstrequal{#1}{n3_orb_nonsync}{forty-four}{%
  \ifstrequal{#1}{n3_orb_rt3}{three hundred sixty}{%
  \ifstrequal{#1}{n3_orb_rt4}{fifteen}{%
  \ifstrequal{#1}{n4_arb_irr8}{twenty-six}{%
  \ifstrequal{#1}{n4_arb_irr9}{four}{%
  \ifstrequal{#1}{n4_arb_rt8}{four hundred forty-seven}{%
  \ifstrequal{#1}{n4_arb_rt9}{twelve}{%
  \ifstrequal{#1}{n4_rt9_a2}{two}{%
  \ifstrequal{#1}{n4_rt9_a3}{five}{%
  \ifstrequal{#1}{n4_rt9_a4}{four}{%
  \ifstrequal{#1}{n4_rt9_a5}{one}{%
  \ifstrequal{#1}{poly_cross_1_5}{one hundred fifty-nine}{%
  \ifstrequal{#1}{poly_cross_7_5}{one thousand one hundred one}{%
  \ifstrequal{#1}{primal_k20_n}{five thousand one hundred sixty}{%
  \ifstrequal{#1}{r5_rt}{sixteen}{%
  \ifstrequal{#1}{r5_sum}{nineteen}{%
  \ifstrequal{#1}{sc_avoid_2}{two}{%
  \ifstrequal{#1}{sc_avoid_3}{twenty-one}{%
  \ifstrequal{#1}{sc_avoid_4}{three hundred ninety-five}{%
  \ifstrequal{#1}{sc_avoid_5}{ten thousand one hundred eighty}{%
  \ifstrequal{#1}{sc_ext_2}{one}{%
  \ifstrequal{#1}{sc_ext_3}{seven}{%
  \ifstrequal{#1}{sc_ext_4}{two}{%
  \ifstrequal{#1}{sc_ext_5}{four}{%
  \ifstrequal{#1}{sc_max_at_2}{two}{%
  \ifstrequal{#1}{sc_max_at_3}{three}{%
  \ifstrequal{#1}{sc_max_at_4}{six}{%
  \ifstrequal{#1}{sc_max_at_5}{eight}{%
  \ifstrequal{#1}{shitov_den}{forty-nine thousand nine hundred twenty-three}{%
  \ifstrequal{#1}{shitov_gcd}{sixteen}{%
  \ifstrequal{#1}{shitov_h_den}{sixteen thousand six hundred forty-one}{%
  \ifstrequal{#1}{shitov_h_num}{one hundred twenty-five}{%
  \ifstrequal{#1}{shitov_num}{eight thousand two hundred fifty-seven}{%
  \ifstrequal{#1}{shitov_typo_gcd}{one}{%
  \ifstrequal{#1}{shitov_unred_den}{seven hundred ninety-eight thousand seven hundred sixty-eight}{%
  \ifstrequal{#1}{shitov_unred_num}{one hundred thirty-two thousand one hundred twelve}{%
  \ifstrequal{#1}{sink6_rt}{thirteen}{%
  \ifstrequal{#1}{sink_bin_max_5}{nine}{%
  \ifstrequal{#1}{sink_rys_5}{ten}{%
  \ifstrequal{#1}{sink_rys_6}{fifteen}{%
  \ifstrequal{#1}{sporadics_count}{eight}{%
  \ifstrequal{#1}{szy26_raw_10}{seventy}{%
  \ifstrequal{#1}{szy26_raw_16}{one hundred ninety-six}{%
  \ifstrequal{#1}{szy26_raw_32}{eight hundred seventy}{%
  \ifstrequal{#1}{szy26_raw_4}{eight}{%
  \ifstrequal{#1}{szy26_raw_5}{fourteen}{%
  \ifstrequal{#1}{szy26_raw_6}{twenty-two}{%
  \ifstrequal{#1}{szy26_raw_64}{three thousand seven hundred twenty}{%
  \ifstrequal{#1}{szy26_raw_7}{thirty-one}{%
  \ifstrequal{#1}{szy26_raw_8}{forty-two}{%
  \ifstrequal{#1}{szy26_raw_9}{fifty-five}{%
  \ifstrequal{#1}{szy_av_10}{seventy-four}{%
  \ifstrequal{#1}{szy_av_16}{two hundred twelve}{%
  \ifstrequal{#1}{szy_av_32}{nine hundred thirty-two}{%
  \ifstrequal{#1}{szy_av_4}{eight}{%
  \ifstrequal{#1}{szy_av_5}{fourteen}{%
  \ifstrequal{#1}{szy_av_6}{twenty-two}{%
  \ifstrequal{#1}{szy_av_64}{three thousand nine hundred eight}{%
  \ifstrequal{#1}{szy_av_7}{thirty-two}{%
  \ifstrequal{#1}{szy_av_8}{forty-four}{%
  \ifstrequal{#1}{szy_av_9}{fifty-eight}{%
  \ifstrequal{#1}{szykula_poly_cross}{seven hundred twenty-four}{%
  \ifstrequal{#1}{tel_159}{six hundred sixty-five thousand two hundred eighteen}{%
  \ifstrequal{#1}{tel_first}{forty-two}{%
  \ifstrequal{#1}{tel_perm}{fifty-eight}{%
  \ifstrequal{#1}{tern3_at}{four}{%
  \ifstrequal{#1}{tern3_rt}{three}{%
  \ifstrequal{#1}{w8_rt}{forty-three}{%
  \ifstrequal{#1}{w8_sum}{sixty-five}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}

%% file: main.bbl
\begin{thebibliography}{50}
\bibitem{wielandt1950}
  Wielandt, H. Unzerlegbare, nicht negative Matrizen. \emph{Math.\ Z.} \textbf{1950}, \emph{52}, 642--648.
\bibitem{cerny1964}
  \v{C}ern\'y, J. A note on homogeneous experiments with finite automata. \emph{Mat.-Fyz.\ \v{C}as., Slovensk.\ Akad.\ Vied} \textbf{1964}, \emph{14}, 208--216.
\bibitem{cernypiricka1971}
  \v{C}ern\'y, J.; Pirick\'a, A.; Rosenauerov\'a, B. On directable automata. \emph{Kybernetika, Praha} \textbf{1971}, \emph{7} (4), 289--298.
\bibitem{lovasz1977}
  Lov\'asz, L. Flats in matroids and geometric graphs. In \emph{Combinatorial Surveys: Proc.\ 6th British Combinatorial Conf.}; Academic Press, \textbf{1977}; pp 45--86.
\bibitem{rystsov1977}
  Rystsov, I.\ K. An estimation of the length of a nuclear word for a finite automaton. \emph{Automata, Saratov, Interuniv.\ Sci.\ Collect.} \textbf{1977}, \emph{2}, 43--48.
\bibitem{frankl1982}
  Frankl, P. An extremal problem for two families of sets. \emph{Eur.\ J.\ Comb.} \textbf{1982}, \emph{3} (2), 125--127.
\bibitem{pin1983}
  Pin, J.-\'E. On two combinatorial problems arising from automata theory. \emph{Ann.\ Discrete Math.} \textbf{1983}, \emph{17}, 535--548.
\bibitem{klyachko1987}
  Klyachko, A.\ A.; Rystsov, I.\ K.; Spivak, M.\ A. An extremal combinatorial problem associated with the bound on the length of a synchronizing word in an automaton. \emph{Cybernetics} \textbf{1987}, \emph{23} (2), 165--171.
\bibitem{odlyzko1988}
  Odlyzko, A.\ M. On subspaces spanned by random selections of $\pm 1$ vectors. \emph{J.\ Comb.\ Theory A} \textbf{1988}, 47, 124--133.
\bibitem{eppstein1990}
  Eppstein, D. Reset sequences for monotonic automata. \emph{SIAM J.\ Comput.} \textbf{1990}, \emph{19} (3), 500--510.
\bibitem{rystsov1995}
  Rystsov, I.\ K. Quasioptimal bound for the length of reset words for regular automata. \emph{Acta Cybern.} \textbf{1995}, 12, 145--152.
\bibitem{rystsov1997}
  Rystsov, I.\ K. Reset words for commutative and solvable automata. \emph{Theor.\ Comput.\ Sci.} \textbf{1997}, \emph{172} (1--2), 273--279.
\bibitem{dubuc1998}
  Dubuc, L. Sur les automates circulaires et la conjecture de \v{C}ern\'y. \emph{RAIRO Inf.\ Th\'eor.\ Appl.} \textbf{1998}, \emph{32} (1--3), 21--34.
\bibitem{kari2001}
  Kari, J. A counter example to a conjecture concerning synchronizing words in finite automata. \emph{Bull.\ EATCS} \textbf{2001}, \emph{73}, 146--147.
\bibitem{kari2003}
  Kari, J. Synchronizing finite automata on Eulerian digraphs. \emph{Theor.\ Comput.\ Sci.} \textbf{2003}, \emph{295} (1--3), 223--232.
\bibitem{ananichevvolkov2004}
  Ananichev, D.\ S.; Volkov, M.\ V. Some results on \v{C}ern\'y type problems for transformation semigroups. In \emph{Semigroups and Languages}; World Scientific, \textbf{2004}; pp 23--42.
\bibitem{trahtman2006}
  Trahtman, A.\ N. An efficient algorithm finds noticeable trends and examples concerning the \v{C}ern\'y conjecture. \emph{MFCS 2006}, LNCS 4162, \textbf{2006}; pp 789--800 (\href{https://arxiv.org/abs/0709.1197}{arXiv:0709.1197}).
\bibitem{roman2008}
  Roman, A. A note on \v{C}ern\'y conjecture for automata over 3-letter alphabet. \emph{J.\ Autom.\ Lang.\ Comb.} \textbf{2008}, 13, 141--143.
\bibitem{volkov2008}
  Volkov, M.\ V. Synchronizing automata and the \v{C}ern\'y conjecture. \emph{LATA 2008}, LNCS 5196, \textbf{2008}; pp 11--27.
\bibitem{martyugin2009}
  Martyugin, P.\ V. Complexity of problems concerning reset words for some partial cases of automata. \emph{Acta Cybernet.} \textbf{2009}, \emph{19} (2), 517--536.
\bibitem{ananichevgusevvolkov2010}
  Ananichev, D.\ S.; Gusev, V.\ V.; Volkov, M.\ V. Slowly synchronizing automata and digraphs. \emph{MFCS 2010}, LNCS 6281, \textbf{2010}; pp 55--65.
\bibitem{gusev2011}
  Gusev, V.\ V. Lower bounds for the length of reset words in Eulerian automata. \emph{RP'11}, LNCS 6945 (2011), 180--190.
\bibitem{steinberg2011}
  Steinberg, B. The averaging trick and the \v{C}ern\'y conjecture. \emph{Int.\ J.\ Found.\ Comput.\ Sci.} \textbf{2011}, \emph{22} (7), 1697--1706.
\bibitem{trahtman2011}
  Trahtman, A.\ N. Modifying the upper bound on the length of minimal synchronizing word. \emph{FCT 2011}, LNCS 6914, \textbf{2011}; pp 173--180.
\bibitem{kisielewiczszykula2013}
  Kisielewicz, A.; Szyku\l{}a, M. Generating small automata and the \v{C}ern\'y conjecture. \emph{CIAA'13}, LNCS 7982 (2013), 340--348.
\bibitem{gonzejungerstrahtman2015}
  Gonze, F.; Jungers, R.\ M.; Trahtman, A.\ N. A note on a recent attempt to improve the Pin--Frankl bound. \emph{Discrete Math.\ Theor.\ Comput.\ Sci.} \textbf{2015}, \emph{17} (1), 307--308.
\bibitem{kisielewicz2015}
  Kisielewicz, A.; Kowalski, J.; Szyku\l{}a, M. Computing the shortest reset words of synchronizing automata. \emph{J.\ Comb.\ Optim.} \textbf{2015}, \emph{29} (1), 88--124.
\bibitem{szykulavorel2016}
  Szyku\l{}a, M.; Vorel, V. An extremal series of Eulerian synchronizing automata. \emph{DLT 2016}, LNCS 9840, \textbf{2016}; pp 380--392 (\href{https://arxiv.org/abs/1604.02879v2}{arXiv:1604.02879v2}).
\bibitem{szykula2018}
  Szyku\l{}a, M. Improving the upper bound on the length of the shortest reset word. \emph{STACS 2018}, LIPIcs 96, \textbf{2018}; pp 56:1--56:13 (\href{https://arxiv.org/abs/1702.05455v5}{arXiv:1702.05455v5}).
\bibitem{ananichevvorel2019}
  Ananichev, D.\ S.; Vorel, V. A new lower bound for reset threshold of binary synchronizing automata with sink. \emph{J.\ Autom.\ Lang.\ Comb.} \textbf{2019}, \emph{24} (2--4), 153--164.
\bibitem{debondtdonzantema2019}
  de Bondt, M.; Don, H.; Zantema, H. Lower bounds for synchronizing word lengths in partial automata. \emph{Int.\ J.\ Found.\ Comput.\ Sci.} \textbf{2019}, \emph{30} (1), 29--60 (\href{https://arxiv.org/abs/1801.10436v3}{arXiv:1801.10436v3}).
\bibitem{shitov2019}
  Shitov, Y. An improvement to a recent upper bound for synchronizing words of finite automata. \emph{J.\ Autom.\ Lang.\ Comb.} \textbf{2019}, \emph{24} (2--4), 367--373 (\href{https://arxiv.org/abs/1901.06542v1}{arXiv:1901.06542v1}).
\bibitem{debondtdonzantema2021}
  Don, H.; Zantema, H.; de Bondt, M. Slowly synchronizing automata with fixed alphabet size. \emph{Inf.\ Comput.} \textbf{2021}, \emph{279}, 104614 (\href{https://arxiv.org/abs/1609.06853v5}{arXiv:1609.06853v5}).
\bibitem{karivolkov2021}
  Kari, J.; Volkov, M.\ V. \v{C}ern\'y's conjecture and the road colouring problem. In \emph{Handbook of Automata Theory, Vol.\ I}; EMS, \textbf{2021}; pp 525--565.
\bibitem{ferensszykulavorel2021}
  Ferens, R.; Szyku\l{}a, M.; Vorel, V. Lower bounds on avoiding thresholds. \emph{MFCS'21}, LIPIcs 202 (2021), 46:1--46:14.
\bibitem{debondt2022}
  de Bondt, M. A short and elegant proof of a theorem of J.-E. Pin. Preprint, \href{https://arxiv.org/abs/1811.11660v3}{arXiv:1811.11660v3}, \textbf{2022} (v1 2018).
\bibitem{volkov2022}
  Volkov, M.\ V. Synchronization of finite automata. \emph{Russian Math.\ Surveys} \textbf{2022}, \emph{77} (5), 819--891.
\bibitem{szykula2026}
  Szyku\l{}a, M. Synchronizing automata: Open problems. \emph{EPTCS} \textbf{2026}, \emph{451}, 33--47 (\href{https://arxiv.org/abs/2608.24245v2}{arXiv:2608.24245v2}).
\bibitem{berlinkov2012}
  Berlinkov, M.\ V. Synchronizing automata on quasi Eulerian digraph. \href{https://arxiv.org/abs/1203.3402}{arXiv:1203.3402}, \textbf{2012}.
\bibitem{berlinkovszykula2014}
  Berlinkov, M.; Szyku\l{}a, M. Algebraic synchronization criterion and computing reset words. \href{https://arxiv.org/abs/1412.8363}{arXiv:1412.8363}, \textbf{2014}.
\bibitem{gusevpribavkina2014}
  Gusev, V.\ V.; Pribavkina, E.\ V. Reset thresholds of automata with two cycle lengths. \href{https://arxiv.org/abs/1403.3992}{arXiv:1403.3992}, \textbf{2014}.
\bibitem{behaguejohnson2022}
  Behague, N.\ C.; Johnson, J.\ R. Synchronizing times for $k$-sets in automata. \emph{Electron.\ J.\ Combin.} \textbf{2022}, \emph{29}(3), P3.41 (\href{https://arxiv.org/abs/2008.12166}{arXiv:2008.12166}).
\bibitem{berlinkovferensszykula2021}
  Berlinkov, M.\ V.; Ferens, R.; Szyku\l{}a, M. Preimage problems for deterministic finite automata. \emph{J.\ Comput.\ Syst.\ Sci.} \textbf{2021}, \emph{115}, 214--234 (\href{https://arxiv.org/abs/1704.08233}{arXiv:1704.08233}; doi:\href{https://doi.org/10.1016/j.jcss.2020.08.002}{\nolinkurl{10.1016/j.jcss.2020.08.002}}).
\bibitem{miccinesi2026}
  Miccinesi, M. Certificates for short extending words in a finite automaton. \href{https://arxiv.org/abs/2609.21603}{arXiv:2609.21603}, \textbf{2026}.
\bibitem{wangdong2026a}
  Wang, Q.; Dong, D. Avoid-or-compress words for reachable images missing four or five states. \href{https://arxiv.org/abs/2610.39833}{arXiv:2610.39833}, \textbf{2026}.
\bibitem{zhu2026}
  Zhu, Y. The \v{C}ern\'y conjecture for one-cluster automata via annular spectral descent. \href{https://arxiv.org/abs/2607.19675}{arXiv:2607.19675}, \textbf{2026}.
\bibitem{rodaroventuri2026}
  Rodaro, E.; Venturi, R. On the structure of possible minimal counterexamples to the \v{C}ern\'y conjecture. \href{https://arxiv.org/abs/2612.02285}{arXiv:2612.02285}, \textbf{2026}.
\bibitem{wangdong2026b}
  Wang, Q.; Dong, D. An asymptotic bound of $0.111n^3$ for the reset thresholds of synchronizing automata. \href{https://arxiv.org/abs/2612.32328}{arXiv:2612.32328}, \textbf{2026}.
\bibitem{oeisA230401}
  OEIS Foundation Inc. Sequence A230401: Number of nonisomorphic synchronizing binary $n$-state automata without output under input permutations. \url{https://oeis.org/A230401} (accessed 2026-11-22).
\bibitem{oeisA245686}
  OEIS Foundation Inc. Sequence A245686: Number of nonisomorphic synchronizing strongly connected binary $n$-state automata without output under input permutations. \url{https://oeis.org/A245686} (accessed 2026-11-22).
\end{thebibliography}
